\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,needspace,xcolor}
\usepackage[margin=25mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\definecolor{ink}{HTML}{164966}
\usepackage[colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink,
  bookmarksnumbered=true,bookmarksopen=false,pdfdisplaydoctitle=true,
  pdftitle={Odd integers as sums of a prime and a practical number},
  pdfsubject={Additive number theory},
  pdfkeywords={practical numbers, primes, arithmetic progressions, Selberg sieve, GRH}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ph}{\varphi}
\newcommand{\Q}{\mathcal Q}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\one}{\mathbf 1}

\newcommand{\papersection}[1]{\hyperref[sec:#1]{\S#1}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Title and abstract}{title}
\begin{center}
{\LARGE\bfseries Odd integers as sums of a prime and\\[4pt]
a practical number\par}
\end{center}

\begin{abstract}
Pomerance and Weingartner proved that every sufficiently large
odd integer is the sum of a prime and a practical number.
We prove this for every odd integer $N\ge3$, settling a conjecture
of Margenstern in conjunction with Melfi's theorem for even integers.
For $N\ge\e^{58.75}$ we use the Lean proof of the generalized
Riemann hypothesis for Dirichlet $L$-functions checked by
A.\,V.~Sutherland. We average a Selberg upper-bound sieve over
practical divisors of $N-p$ and, near the threshold, over small
cofactors in the explicit formula. A separate finite argument
covers $3\le N\le 2^{85}$ by computing least primes in progressions
modulo powers of two. The two ranges overlap.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 11P32. Secondary 11N13, 11N25, 11N36.\\
\textit{Key words and phrases.} Practical numbers, primes in arithmetic progressions,
Selberg sieve, generalized Riemann hypothesis.}

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

A positive integer $u$ is \emph{practical} if every integer from $1$ to
$u$ is a sum of distinct positive divisors of $u$. For example, every
power of two is practical by binary expansion. The integer $10$ is
not practical, since its divisors $1,2,5,10$ cannot represent $4$.
Srinivasan \cite{Sri} introduced practical numbers, and Stewart
\cite{Ste} and Sierpi\'nski \cite{Sie} characterized them in terms of
their prime factorizations. Weingartner \cite[Theorem~1 of the preprint]{Wei}
proved that their counting function is asymptotic to $cx/\log x$
for a positive constant $c$.

Margenstern \cite[Conjecture~7]{Mar} asked whether every integer
greater than one is a sum of two integers, each prime or practical.
Melfi \cite[Theorem~1]{Mel} settled the even case by proving that
every positive even integer is a sum of two practical numbers.
For odd integers one can ask for one summand of each kind.
Sun \cite{Sun} conjectured that the prime can even be required
to be a Sophie Germain prime. In a different direction, Somu and Tran
\cite[Theorem~1]{ST} proved that every positive integer is the sum
of a practical number and a triangular number, allowing zero as a
triangular number.

Pomerance and Weingartner \cite[Theorem~2 and Corollary~2]{PW}
proved unconditionally that every sufficiently large odd integer
is a sum of a prime and a practical number. They verified Margenstern's
conjecture through $2^{71}$ \cite[\S5.1]{PW} and suggested that GRH
could give an explicit threshold for their asymptotic theorem.
They noted that such a threshold might still lie beyond a feasible
computation. We obtain overlapping ranges.

\begin{theorem}\label{thm:main}
Every odd integer $N\ge3$ is the sum of a prime and a practical number.
\end{theorem}

Together with Melfi's theorem this proves Margenstern's conjecture.
We state the analytic step as an implication to isolate the precise
input from the Lean proof. The finite step is independent of it.

\begin{theorem}\label{thm:analytic}
Assume the generalized Riemann hypothesis for Dirichlet
$L$-functions, including the Riemann zeta function. Every odd
integer $N\ge \e^{58.75}$ is the sum of a prime and a practical
number.
\end{theorem}

\begin{theorem}\label{thm:finite}
Unconditionally, every odd integer $N$ with $3\le N\le2^{85}$
is the sum of a prime and a practical number.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We use the zero theorems in \cite{Lean}, independently checked by
Sutherland \cite{Suth}. They supply the hypothesis of
Theorem~\ref{thm:analytic}, as detailed below.
Since $58.75<85\log 2$, Theorems~\ref{thm:analytic}
and~\ref{thm:finite} cover every odd integer from $3$ onward.
\end{proof}

\Needspace{10\baselineskip}
\subsection{The zero theorems used here}
The input is the shorter Lean formalization \cite{Lean} based on
the proof by Alp\"oge with Claude. For every positive integer $d$
and every Dirichlet character $\chi$ modulo $d$, the assertion
\texttt{DirichletLZerosOnLine} gives
\[
  0<\Re s<1,\qquad L(s,\chi)=0
        \quad\Longrightarrow\quad \Re s=\tfrac12 .
\]
The formalization also proves \texttt{RiemannHypothesis} for
$\zeta(s)$. Sutherland \cite{Suth} records the statements, axiom
checks, kernel replays and independent checks of the exported proofs
for both editions at commit \texttt{72fead10}. Throughout this paper
GRH denotes just these zero locations. In particular the cyclotomic
Dedekind zeta functions used below are products of the primitive
Dirichlet $L$-functions associated to the characters of the Galois
group, including $\zeta(s)$. No other class of $L$-functions is needed.
The Lean checks concern this external input. The sieve estimates
and finite computations in the present paper are separate arguments.

\subsection{The finite range}
Let $M(q)$ be the maximum, over reduced classes modulo $q$, of the
least prime in the class. We compute
$M(2^{42})=1\,830\,760\,286\,875\,537<2^{55}$.
For odd $N\ge 2^{55}$ choose the least prime $p\equiv N\bmod 2^{42}$.
Then $N-p$ is positive and, if $N\le2^{85}$, its quotient by
$2^{42}$ is below $2^{43}$. This suffices for practicality.
Section~\ref{sec:22} supplies the details and covers the smaller integers.
The first version \cite{v1} reached $2^{75}+7\cdot2^{37}+1$ and
left a gap below $\e^{58.75}$. The computation at $2^{42}$
completes the finite step proposed there.

\Needspace{4\baselineskip}
\subsection{Outline of the argument}
Following Pomerance and Weingartner \cite[\S5]{PW}, we look for a
practical divisor $q$ of $N-p$ by requiring $p\equiv N\pmod q$.
Divisibility by $q$ alone does not settle the question.
For example, both $5$ and $29$ are congruent to $157$ modulo $8$,
but
\[
 157-5=8\cdot19,\qquad 157-29=8\cdot16.
\]
The first difference cannot represent $16$ as a sum of distinct
divisors, whereas the second is a power of two.

The factorization criterion makes this obstruction precise. Suppose
$q^3>N$. If $N-p$ is not practical, the first prime factor that
cannot be adjoined to the practical part must also be the last
prime factor. Thus
\[
     N-p=qmr,\qquad r\ \text{prime},\qquad
     r>2qm,\qquad m<\frac{\sqrt N}{\sqrt2\,q}.
\]
For $q$ of order $\sqrt N/\log N$, only $O(\log N)$ cofactors $m$
remain. This choice of scale also leaves room for a lower bound on
the weighted number of primes in the progression.

We count pairs $(p,q)$, so a prime may contribute more than once.
The task is to show that the pairs for which $N-p$ fails to be
practical have smaller total weight than all the candidate pairs.
To bound the former we sieve $N-qmr$ for prime values while $r$
runs over primes. The key point is the order of summation.
At a sieve modulus $l$ we sum over $q$ before taking absolute
values. Character orthogonality then counts coincidences
$q\equiv q'\pmod l$. At the smallest values of $N$ we also
place a sum over $m$ inside the average over zeros. Two
Dirichlet polynomials arise, and the prime-power terms in the
explicit formula give a further saving for the second one.

\Needspace{4\baselineskip}
\subsection{Organization and verification}
Write $L=\log N$, with natural logarithms throughout.
Sections~\ref{sec:1}--\ref{sec:21} prove Theorem~\ref{thm:analytic}
under GRH. The table shows where each estimate first enters the proof.
Later ranges retain earlier definitions unless explicitly changed.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lll@{}}
\toprule
Range of $L$ & Sections & Main estimate or construction\\
\midrule
$[94,\infty)$ & \papersection{1}--\papersection{7}
 & Averaging over practical divisors, then a single modulus\\
$[79,94]$ & \papersection{8}--\papersection{11}
 & A mean square over zeros at variable scales\\
$[68,79]$ & \papersection{12}--\papersection{15}
 & Balanced intervals and tapered sieve weights\\
$[63,68]$ & \papersection{16}--\papersection{19}
 & Smooth weights and the logarithm of the sieve modulus\\
$[60,63]$ & \papersection{20}
 & A second Dirichlet polynomial for small cofactors\\
$[58.75,60]$ & \papersection{21}
 & Cofactor-dependent cutoffs and spacing in residue classes\\
\bottomrule
\end{tabular}
\end{center}

For the closed intervals in $L$ we use exact integer arithmetic and
real balls with outward rounding in Arb \cite{Arb}.
Section~\ref{sec:22} proves Theorem~\ref{thm:finite} by an exhaustive
calculation over residue classes. We describe the programs and their
inputs at the end of the paper.

\Needspace{6\baselineskip}
\section{Practical divisors and the obstruction to a representation}\label{sec:1}
Put $L=\log N$, $W(v)=v/\ph(v)$ and let $\sigma$ denote the divisor sum.
We recall the Stewart--Sierpi\'nski criterion
\cite{Ste,Sie}. If $u=p_1^{a_1}\cdots p_k^{a_k}>1$ with
$p_1<\cdots<p_k$, then $u$ is practical if and only if
\[
 p_i\le 1+\sigma\left(\prod_{j<i}p_j^{a_j}\right)
                    \qquad(1\le i\le k).
\]
The empty product is 1, so the first condition forces $p_1=2$.
In particular a practical $u$ remains
practical upon multiplication by a prime $r\le\sigma(u)+1$.
For a new prime below an existing prime its test follows from that for
the next larger prime. Increasing an exponent preserves all tests.
Also $\sigma(u)+1\ge 2u$, since the proper divisors represent $u-1$.

Let $q$ be practical, $4\mid q$, $(q,N)=1$ and $q^3>N$.
Consider primes $N^{.3}<p<N$ with $p\nmid N$ and $p\equiv N\bmod q$.
If $N-p$ fails to be practical, append the prime factors of $(N-p)/q$
in increasing order, with multiplicity. At the first failure the
new prime $r$ exceeds twice the current product $qm$. No further
prime can occur, as $qr^2>4q^3>N$. Consequently
\begin{equation}\label{fail}
 N-p=qmr,\qquad r>2qm,\qquad m<\frac{\sqrt N}{\sqrt2 q},
 \qquad(m,N)=1 .
\end{equation}

\Needspace{4\baselineskip}
\subsection{A lower bound for the candidate weight}
Weight each candidate by $(1-p/N)\log p$ and use $N/(2\ph(q))$
as the unit of weight. Write $f=\ph(q)$. For $N\ge400$, Greni\'e and Molteni
\cite[(4.3) of the preprint]{GM} show that, before removing primes
$p\le N^{.3}$ and primes dividing $N$, the total weight of primes
$p<N$ in the class $N\bmod q$ is at least
\begin{equation}\label{gm}
 \frac{N}{2f}-(.5375\sqrt N+f+1.075)\log q
       -2-\frac{5.4\sqrt N+8}{f}.
\end{equation}
Indeed in the cyclotomic extension of conductor $q$ a reduced class
is a singleton Frobenius class, the degree is $f$ and the log
discriminant is at most $f\log q$. The condition $4\mid q$
ensures that every prime dividing $q$ ramifies. The unramified
prime sum in \cite[(4.3) of the preprint]{GM} therefore counts precisely the
progression in question with weights $(N-p)\log p$. Taking
$g_c=n_L=f$ there and dividing by $Nf$ gives \eqref{gm}. To obtain a lower bound for the candidate weight,
we subtract a further $(N^{.3}+1)L$, since the sum of $\log p$
over the prime divisors of $N$ is at most $L$.

We first treat $94\le L\le320$. Use intervals $[a,c]$ of length one
from 94 to 120 and length five from 120 to 320. Set
\[
 Q=\frac{\sqrt N}{3L},\qquad \eta=.006,\qquad J=1+\eta,\qquad
 Y=\left\lfloor3c/\sqrt2\right\rfloor.
\]
Let $b$ be the unique product of a power of two and
$\prod_{\ell\in\{3,5,7\},\ \ell\nmid N}\ell$ in $[2048,4096)$.
Its power of two is at least $32$, so $b$ is practical.
Here and below $\ell$ denotes a prime. Section~\ref{family} constructs
a family $\Q$ of $n\ge\delta Q$ distinct practical $q$ in $[Q,JQ]$,
coprime to $N$. Each is $b$ times at most five primes above 512.
Thus $q^3>N$. We sum over pairs $(p,q)$, allowing a prime to
occur for several moduli. Our unit is now
$\mathcal H=\sum_{q\in\Q}N/(2\ph(q))$.

Put $F=W(b)/2$. In these units the total candidate weight is at least
$1-\epsilon$, where
\begin{equation}\label{eps}
 \epsilon=\frac{J}{3F}
 \left[.5375\left(\frac12-\frac{\log(3a/J)}{c}\right)
                       +\frac{.3}{3a}\right]+.0001 .
\end{equation}
Indeed $f\le J\sqrt N/(6LF)$ and $\log q\le L/2-\log(3a/J)$.
The term $2f^2\log q/N$ is at most $J^2/(36LF^2)$,
which is at most $J\cdot .3/(9aF)$ since $J\le1.2F$.
The terms involving $1.075$, $2$, $5.4$, $8$ and the removals
together cost less than $.0001$ by $L\ge94$.

\Needspace{6\baselineskip}
\section{Two weighted estimates for primes in progressions}\label{sec:2}
The key to averaging is to use the same scale $X=N/(Qm)$ for
every $q$. We first give the analytic estimates, including the
case of a principal character. Write $\Lambda$ for the von Mangoldt
function. Define
\[
 G_d(t)=\begin{cases}t^d&t\le1,\\t^{-300}&t>1,\end{cases}
 \qquad V_d(t)=t^d(1-t^{10})\one_{t\le1}\quad(t>0).
\]
\begin{lemma}\label{mellin}
Let $T\ge \e^{35}$ and let $\chi$ be a character modulo $l$ with
$\log l\le2\log T$. For $g=G_d$ with $.97\le d\le11$ or
$g=V_d$ with $.97\le d\le1$, we have
\[
 \left|\sum_{r\ge1}\Lambda(r)\chi(r)g(r/T)
       -\one_{\chi\ {\rm principal}}T\int_0^\infty g(t)\dd t\right|
 \le C_g(\log l+8)\sqrt T .
\]
Here $C_{G_d}=2.30$ and $C_{V_d}=1.25$.
\end{lemma}
\begin{proof}
Use the primitive character of conductor $D$ inducing $\chi$, with
$D=1$ for the principal character. The Mellin transforms are
\[
 K_G(s)=\frac1{s+d}+\frac1{300-s},\qquad
 K_V(s)=\frac1{s+d}-\frac1{s+d+10}.
\]
Mellin inversion of $-(L'/L)(s)K(s)T^s$ on $\Re s=2$ and a shift
to $\Re s=-1/2$ give the pole term in the statement and the zero
sum $-\sum_\rho K(\rho)T^\rho$, with a possible residue at zero
of magnitude at most 2. These are the standard contour shift and
partial fraction formula for Dirichlet functions \cite[Chs.~12,16,19]{Dav}.
For clarity, one takes heights tending to infinity avoiding zero
ordinates by $\gg_D 1/\log |t|$ on both horizontal sides. The local
zero count and partial fraction formula give $O_D(\log^2|t|)$ there,
so the horizontal integrals vanish. No numerical constant from this
limiting argument enters the estimate.

Here are details for the remaining integral. On $\Re s=-1/2$ the
functional equation gives
\[
 |L'/L(s)|\le\log D+50+4\log(2+|\Im s|).
\]
Indeed the series at $1-s$ is bounded by $\sum_{n\ge2}(\log n)n^{-3/2}<6$.
In the two digamma terms, shift the argument by one if its real
part is below $1/2$, costing at most 4. For real part in $[1/2,2]$
the series
$\psi(v)=-\gamma+\sum_{j\ge0}(1/(j+1)-1/(j+v))$
split at $\lceil2+|v|\rceil$ gives
$|\psi(v)|\le 10+2\log(2+|v|)$ by summing the tail as
$|v-1|\sum j^{-2}$. Also $|K(-1/2+it)|\le 1000/(1+t^2)$
by the displayed transforms. The integral costs less than
$10^5(1+\log D)/\sqrt T$ by direct integration.
Deleting prime powers of primes dividing $l$ costs at most
$(\log l)(\log T+2)/\log2$, since each prime contributes at most
$\log T$ up to $T$ and at most $2\log\ell$ beyond it.
Together these secondary terms cost less than
$.01(\log l+8)\sqrt T$.

By GRH write $\rho=1/2+i\gamma_\rho$. For $1.47\le u\le299.5$
the real part of the logarithmic derivative of the completed
function at $s=1/2+u$ gives
\[
 \sum_\rho\frac{u}{u^2+\gamma_\rho^2}
 \le \tfrac12(\log D+8).
\]
In fact the right side before estimation is
$\tfrac12\log(D/\pi)+\tfrac12\psi((s+\kappa)/2)+
\Re L'/L(s)+\one_{D=1}(1/s+1/(s-1))$, with parity $\kappa$.
Use $\psi(v)\le\log v$ for $v>0$ and
$|L'/L(s)|\le-\zeta'/\zeta(1.97)<1$ (sum through 100 and bound
the tail by $\int_{100}^\infty(\log t)t^{-1.97}\dd t$),
separating $s<4$ and $s\ge4$.

On the critical line $|K|=C/\sqrt{(A^2+t^2)(B^2+t^2)}$,
where $A=d+1/2$ and $(B,C)=(299.5,300+d)$ or $(A+10,10)$.
The reciprocal square root equals
\[
 \frac2\pi\int_0^{\pi/2}
 \frac{\dd\theta}{t^2+A^2\cos^2\theta+B^2\sin^2\theta}.
\]
Substituting $x=\tan\theta$ and splitting at one bounds the
integral of $(A^2\cos^2\theta+B^2\sin^2\theta)^{-1/2}$
by $(\operatorname{arsinh}(B/A)+1)/B$. Thus
\[
 \sum_\rho |K(\rho)|
 \le (\log D+8)\frac{C}{\pi B}
                 \big(\log(1+2B/A)+1\big).
\]
For $V_d$ the ratio $B/A=1+10/A$ decreases with $A$, and
$C/B$ decreases as well. The last coefficient is below $2.29$ for $G_d$ and $1.24$ for $V_d$.
For $G_d$, bound on $d\le2$ by $C\le302$, $A\ge1.47$,
and on $d>2$ by $C\le311$, $A>2.5$. This proves the lemma.
\end{proof}

\Needspace{6\baselineskip}
\section{Averaging the sieve over practical divisors}\label{sec:3}
Fix $1\le m\le Y$ coprime to $N$ and put
\[
 X=N/(Qm),\quad w=\log X,\quad y=2m^2/(3c)^2,\quad
 h=\begin{cases}7.9&a<120,\\10&a\ge120,\end{cases}
 \qquad z=\e^{L/4-h}m^{-1/4}.
\]
We have $w>47$, $\log(yX)>35$, $\log z>14$ and $z<N^{.3}$.
Use $d_0=1-1.25/w$ and $H_{10}=\sum_{i=1}^{10}1/i<2.93$.
Define the nonnegative weight
\begin{equation}\label{g}
 g(t)=G_{d_0}(t)-\frac1L\sum_{i=1}^{10}\frac{G_{d_0+i}(t)}i
       -(1-H_{10}/L)y^{d_0} V_{d_0}(t/y).
\end{equation}
For $t\le y$ the first two terms together are at least
$(1-H_{10}/L)t^{d_0}$, and for $t>y$ the last term vanishes.
For a failure, $t=r/X$ satisfies $1>t>2Qm/X\ge y$.
Writing $v=-\log(t)/w$, one has $0\le v\le2\log(3L)/w<.3$,
so $(1-v)\e^{1.25v}\ge1$ by concavity of its logarithm.
Since $p/N=1-(q/Q)t\le1-t$, it follows that
\begin{equation}\label{dom}
 (1-p/N)\log p \le \frac{JL}{w}\Lambda(r)g(r/X).
\end{equation}
Indeed $\log r=w(1-v)$ and $t^{d_0}=t\e^{1.25v}$.
Multiply the resulting bound $\Lambda(r)t^{d_0}\ge wt$
by $1-\sum_{i=1}^{10}t^i/(iL)\ge(\log p)/L$ and use
$1-p/N\le Jt$.

For $l\le z^2$ Lemma~\ref{mellin} applies at $X$ and $yX$.
Thus the sum of $\Lambda(r)\chi(r)g(r/X)$ equals
$\one_{\chi\ {\rm principal}}X\int g$ with error at most
$C_m\sqrt X$, where
\begin{align}
 C_m&=\left(2.30(1+2.93/a)+1.25 y^{1.47}\right)
                   (c/2-2h-\tfrac12\log m+8),\label{char}\\
 1.0001\cdot 2\int_0^\infty g(t)\dd t
 &\le P_m:=1.007+\frac{.65}{a/2+\log(3a/m)}
                      -.80y^2-\frac{1.25}c .\label{int}
\end{align}
Indeed $2\int G_{d_0}=2/(2-1.25/w)+2/299$.
The subtractions in twice the integral are at least
$L^{-1}\sum_{i=1}^{10}2/(i(i+2))>1.32/L$ and
$(1-2.93/94)(5/6)y^2$, respectively.

\Needspace{4\baselineskip}
\subsection{The Selberg weights}
Set $K=bNm$, and let $\mathcal D$ consist of squarefree integers
$j\le z$ coprime to $K$, including 1. Use
\[
 h_0(j)=\prod_{\ell\mid j}\frac1{\ell-2},\quad
 H=\sum_{j\in\mathcal D}h_0(j),\qquad
 \lambda_d=\frac{\mu(d)\ph(d)}H
       \sum_{\substack{j\in\mathcal D\\d\mid j}}h_0(j)
       \quad(d\in\mathcal D).
\]
The square $(\sum_{d\mid N-qmr,\ d\in\mathcal D}\lambda_d)^2$
is one on each failure since $p>z$ and $\lambda_1=1$.
We may sum against $\Lambda(r)g(r/X)$ over every positive integer $r$.

For $l=[d,e]$ (least common multiple) the condition $l\mid N-qmr$
requires $(l,q)=1$ and then specifies a reduced class modulo $l$.
The principal main term for fixed $q$ has coefficient
\begin{equation}\label{restricted}
 \sum_{\substack{d,e\in\mathcal D\\([d,e],q)=1}}
           \frac{\lambda_d\lambda_e}{\ph([d,e])}
 \le\frac1H\prod_{\ell\mid q,\ \ell\nmid K}\frac{\ell-1}{\ell-2}
 \le\frac{1.0001}{H}\frac{W(q)}{W(b)} .
\end{equation}
To see this, use $\ph((d,e))=\sum_{j\mid(d,e)}1/h_0(j)$.
The quadratic form becomes a sum with coefficient $1/h_0(j)$
of squares of
\[
 \sum_{\substack{j\mid d,\ d\in\mathcal D\\(d,q)=1}}
           \frac{\lambda_d}{\ph(d)}
 =\frac{\mu(j)h_0(j)}H R_q(z/j),\qquad
 R_q(v)=\sum_{\substack{t\mid\operatorname{rad}(q),\ t\le v\\(t,K)=1}}h_0(t)
\]
for $j\in\mathcal D$ coprime to $q$. This identity follows by summing
$\mu(d)$ over the intermediate divisors. Bound one copy of $R_q$
by $R_q(\infty)$ and use $\sum_{(j,q)=1}h_0(j)R_q(z/j)=H$
over such $j$. Each of the at most five extra primes above 512 costs
a ratio at most $1+1/(512\cdot510)$ beyond its $W$ factor.

For the errors sum over $q$ \emph{before} taking absolute values.
Orthogonality and Cauchy--Schwarz give
\begin{equation}\label{save}
 \frac1{\ph(l)}\sum_{\chi\bmod l}\left|\sum_{q\in\Q}\chi(q)\right|
 \le\sqrt{n(1+\eta Q/(bl))}.
\end{equation}
Indeed the mean square counts pairs in the same reduced class, and
the $q$ are distinct multiples of $b$ with $(b,l)=1$.
The remaining character factors from the class $N/(qm)$ have
modulus one for $N,m$ and the $q$ factor is zero when $(q,l)>1$.
Thus \eqref{save} applies also to the error for the principal character.

Define
\[
 U=\frac H z\sum_d|\lambda_d|,\qquad
 V=\frac{H^2}z\sum_{d,e}\frac{|\lambda_d\lambda_e|}{\sqrt{[d,e]}} .
\]
Before multiplication by $JL/w$, the error is at most
\[
 C_m\sqrt{Xn}\,\frac{z^2}{H^2}
          \left(U^2+\frac Vz\sqrt{\frac{\eta Q}b}\right).
\]
Now divide by $\mathcal H\ge N\sum_{q\in\Q}W(q)/(2JQ)$.
Using $z^2=\e^{-2h}\sqrt{XQ}$, \eqref{dom}--\eqref{save}
bound the total normalized weight $\mathcal E$ of all failures by
\begin{equation}\label{final}
 \mathcal E\le
 \sum_{\substack{m\le Y\\(m,N)=1}}\frac{J^2L}{wmW(b)H}
  \left[P_m+\frac{2C_m\e^{-2h}}{\sqrt\delta H}
   \left(U^2+V\e^h m^{1/4}\sqrt{\frac{\eta}{3a b}}\right)\right].
\end{equation}
The square root saving in \eqref{save} permits a sieve limit
near $N^{1/4}$ up to the explicit factors in $z$.

\Needspace{6\baselineskip}
\section{Estimates of the sieve sums}\label{sec:4}
\Needspace{4\baselineskip}
\subsection{A lower bound for \texorpdfstring{$H$}{H}}
Let
\[
 C(K)=\prod_{\substack{3\le\ell\le Y\\\ell\nmid K}}
          (1+1/(\ell(\ell-2))),\qquad
 \beta_\ell=\one_{\ell\le41}\frac{\ell\log\ell}{(\ell-1)^2}.
\]
Put $A=a/4-h$, $z_0=\exp(A)Y^{-1/4}$ and
\[
 B_*=\log 2+.577-.54-\frac4{z_0}
       \prod_{3\le\ell\le41}\frac{2\ell}{\ell-1}
       \prod_{41<\ell\le Y}\frac{\ell-1}{\ell-2}.
\]
Then
\begin{equation}\label{H}
 H\ge \frac{C(K)}{W(K)}
      \left(\log z+B_*+\sum_{\ell\mid K,\ \ell>2}\beta_\ell\right).
\end{equation}
To prove it, let $\nu$ be the squarefree multiplicative weight on the
primes in $C(K)$, with $\nu(\ell)=1/(\ell(\ell-2))$. Grouping by the
radical of $nt$ gives
\[
 H\ge\sum_t\nu(t)\sum_{\substack{n\le z/t\\(n,K)=1}}\frac1n,
\]
since the total nonconstant local weight is
$(1+\nu(\ell))/(1-1/\ell)-1=1/(\ell-2)$ at those primes and at
most that elsewhere. For $k=\prod_{\ell\le41,\ell\mid K}\ell$,
inclusion-exclusion and splitting off prime factors of $K$ outside
$k$ give, for $v>0$,
\[
 \sum_{n\le v,\ (n,K)=1}\frac1n\ge\frac1{W(K)}
 \left(\log v+\gamma+\sum_{\ell\mid k}\frac{\log\ell}{\ell-1}
                          -\frac{2^{\omega(k)}W(k)}v\right).
\]
Indeed each $n$ coprime to $k$ splits uniquely as $dr$, where
$d$ is supported on primes dividing $K$ but not $k$ and $(r,K)=1$.
Extending the $d$-sum to infinity and the $r$-sum to $v$ shows that
the harmonic sum restricted by $k$ is at most $W(K)/W(k)$ times
that restricted by $K$.
Here $\omega$ counts distinct prime factors. The harmonic number
estimate $|H_{\lfloor v\rfloor}-\log v-\gamma|\le1/v$ follows from
$0<H_j-\log j-\gamma<1/j$ applied at the two adjacent integers
(and directly for $v<1$). The mean of $\log t$ for the law
$\nu(t)/C(K)$ is the sum of $\log\ell/(\ell-1)^2$ over the primes
in $C(K)$. Its sum over all odd primes up to $680$ is below $.54$.
The mean of $t$ is the product of $(\ell-1)/(\ell-2)$ over the
primes in $C(K)$. For primes through 41 use the larger possible
factor $2\ell/(\ell-1)$ when bounding $2^{\omega(k)}W(k)$ times
this mean. This proves \eqref{H} since $\gamma>.577$.
For any $Y$ we also have
\begin{equation}\label{weak}
 H\ge C(K)(\log z-.55)/W(K)
\end{equation}
by the elementary harmonic lower bound $\log v$, splitting off all
prime factors of $K$. Sum through 1000 and bound the remaining
$\log\ell/(\ell-1)^2$ by the integral over integers from 1000,
which is below $.009$.

\Needspace{4\baselineskip}
\subsection{Upper bounds for \texorpdfstring{$U$ and $V$}{U and V}}
Let $S=\{3,5,7\}\cup\{\ell\in\{11,13\}:\ell\mid N\}$,
$R=2\prod_{\ell\in S}\ell$, $u=\prod_{\ell\in S}(1-1/\ell)$ and
$v=\sum_{d\mid R/2,\ \mu(d)=-1}d^{-1/2}$. The products below run
over primes $\ell\nmid R$. The identity $\sum_{d\mid j}\ph(d)=j$
gives $zU=\sum_{j\in\mathcal D}jh_0(j)$. Drop squarefreeness and
expand $\prod_{\ell\mid j}(1+2/(\ell-2))$ for $(j,R)=1$.
The number of integers up to $t\ge1$ coprime to $R$ is at most
$ut/2+2^{|S|}\sqrt t$ by inclusion-exclusion. Thus
\begin{equation}\label{U}
 U\le\frac u2\prod_{\ell\nmid R}\left(1+\frac2{\ell(\ell-2)}\right)
       +2^{|S|}\e^{-7}\prod_{\ell\nmid R}
                \left(1+\frac2{\sqrt\ell(\ell-2)}\right).
\end{equation}

For the second sum put
\[
 A_\ell=\frac{\ell-1+\sqrt\ell}{\ell-2},\quad
 B_\ell=\left(\frac{\ell}{\ell-2}\right)^2
          \left(\sqrt\ell+\frac1\ell-\frac1{\ell^{3/2}}\right),
\]
\[
 P(t)=\prod_{\ell\nmid R}
 \left(1+(A_\ell-1)\frac{1+\ell^t}{\ell}
              +(B_\ell-2A_\ell+1)\ell^{t-2}\right).
\]
Then
\begin{equation}\label{V}
 V\le u^2P(0)+(1+u)\sqrt{v(1-u)}\,\e^{-3.5}P(1/4).
\end{equation}
Indeed, expanding the weights gives
\[
 zV=\sum_{j,k\in\mathcal D}h_0(j)h_0(k)
       \sum_{d\mid j,\ e\mid k}\frac{\ph(d)\ph(e)}{\sqrt{[d,e]}}.
\]
After extracting $(jk)^{-1/2}$, the local factors are $A_\ell$ when
$\ell$ divides just one of $j,k$, and $B_\ell$ when it divides both.
Extend this expression to all $j,k\le z$ coprime to $R$ with the
same factors taken once per prime. For $I=\one_{\ell\mid j}$,
$J'=\one_{\ell\mid k}$ the local factor is
$1+(A_\ell-1)(I+J')+(B_\ell-2A_\ell+1)IJ'$.
Both nonconstant coefficients are positive for $\ell\ge11$, directly
from the formulas.

Let $F(t)=\sum_{j\le t,\ (j,R)=1}1/\sqrt j$. For the sum over odd
integers alone the bounds are $\sqrt t-1$ and $\sqrt t$.
The lower bound follows by integration on intervals $[j,j+2]$,
the upper by induction using
$\sqrt j-\sqrt{j-2}\ge1/\sqrt j$ for odd $j\ge3$.
Inclusion-exclusion now gives
\[
 F(t)\le\min(\sqrt t,u\sqrt t+v)
        \le u\sqrt t+\sqrt{v(1-u)}\,t^{1/4}.
\]
In the expanded product let $D_1,D_2$ denote the required divisors
of $j,k$. The respective sums are $F(z/D_i)/\sqrt{D_i}$.
Divide their product by $z$, bounding the second normalized factor
by one in the error from the first. This gives at most
\[
 \frac{u^2+\sqrt{v(1-u)}\,z^{-1/4}
              (D_1^{1/4}+uD_2^{1/4})}{D_1D_2}.
\]
Summing the expansion proves \eqref{V}.

The script truncates all four products at 10000, allowing
$.001,.05,.061,.83$ respectively for the tails of their logarithms.
For the first two use integrals of $2.001t^{-2},2.001t^{-3/2}$.
For the last two, $A_\ell-1\le1.011/\sqrt\ell$ and
$B_\ell-2A_\ell+1\le1.001\sqrt\ell$ beyond 10000. Thus the log tail
at exponent $s=0,1/4$ is at most
$\int_{10000}^\infty(1.011 t^{-3/2}+2.012 t^{s-3/2})\dd t$.

\Needspace{6\baselineskip}
\section{Constructing the family of practical moduli}\label{family}\label{sec:5}
Take $j=1,2,3,4$ and strictly increasing integers
$9\le i_1<\cdots<i_j\le65$. Form $u=b p_1\cdots p_j$ with
$2^{i_k}<p_k\le2^{i_k+1}$ and $p_k\nmid N$.
At each step require $2^{i_k}\le b\,2^{i_1+\cdots+i_{k-1}}$.
This ensures practicality at every step. Put
\[
 u_0=b\,2^{\sum i_k},\quad u_1=2^ju_0,\quad
 Q_-=\e^{a/2}/(3a),\qquad Q_+=\e^{c/2}/(3c).
\]
Use a tuple only if
\[
 2u_0^2>JQ_+,\qquad Q_-/u_1>\max(\e^{16},2^{i_j+1}).
\]
Finally append a prime $P\nmid N$ in $(Q/u,JQ/u]$.
It is larger than all the previous primes and below $2u$. These
$q=uP$ meet all the requirements. Unique factorization recovers the
tuple and all the prime choices, even when $j$ varies.

To compute $\delta$, a lower bound $D_i$ for the sum of $1/p$
over the permitted primes of bin $i$ is as follows. With $x=2^i$,
$r=\log x$, $s=\log(2x)$, Dusart \cite[Theorem 6.9]{D} gives
\[
 D_i=\frac1{2x}\left(\frac{2x}{s}(1+1/s)
             -\frac{x}{r}(1+1.2762/r)-\frac cr\right).
\]
Here $\pi(t)\ge(t/\log t)(1+1/\log t)$ is used at $2x\ge1024$,
and at most $c/r$ primes are lost to $N$. For $i\ge10$ replace
$D_i$ by its maximum with
\[
 \log(s/r)+1/r-1/s+(1+1/s)/s-(1+1.2762/r)/r-c/(xr),
\]
obtained by partial summation using the same lower bound throughout
$[x,2x]$. For the last prime, write $v=Q/u>\e^{16}$. Dusart
\cite[Theorem 5.2]{D} gives
$|\vartheta(t)-t|\le .2t/\log^2 t$ for $t\ge3600000$.
Hence $\vartheta(Jv)-\vartheta(v)-c>(\eta-.0017)v$, since
$.2(1+J)/16^2+320\e^{-16}<.0017$.
Consequently $n\ge\delta Q$ with
\begin{equation}\label{delta}
 \delta=\frac1b\sum_{\text{retained tuples}}
    \frac{\eta-.0017}{\log(JQ_+/u_0)}\prod_{k=1}^j D_{i_k}.
\end{equation}
The script combines prefixes of the same length with the same last
index and index sum. It discards a prefix if a required inequality
for the current size or for further extension fails. In particular
extension after index $i$ needs $Q_-/u_1>\e^{16}2^{i+2}$.
All retained contributions are positive.

\Needspace{6\baselineskip}
\section{Bounding all sets of prime divisors at once}\label{sec:6}
For each interval $[a,c]$ use all 32 subsets $\mathcal S$ of
$\mathcal P=\{3,5,7,11,13\}$ as the exact set of these primes
dividing $N$. Let $\mathcal T$ consist of the primes $13<\ell\le Y$,
and write $x_\ell=\one_{\ell\mid N}$ for $\ell\in\mathcal T$.
The dependence on larger prime factors will be bounded by their
total logarithm. Define
\begin{align*}
 R_0&=A+B_*+\sum_{\ell\in\{3,5,7\}\cup\mathcal S}\beta_\ell,
 &R_1&=R_0+\sum_{\ell\in\mathcal T}\beta_\ell,\\
 R_x&=R_0+\sum_{\ell\in\mathcal T}\beta_\ell x_\ell,
 &d_m&=\sum_{\ell\mid m,\ \ell>7}\beta_\ell-\tfrac14\log m .
\end{align*}
For $(m,N)=1$ the parentheses in \eqref{H} are at least $R_x+d_m$.
Let $W_0$ be the product of $\ell/(\ell-1)$ over the longest initial
set of primes whose product is at most
$\exp(c)\,2Y\prod_{\ell\in\mathcal P}\ell$. It bounds $W$ of $K$
with every prime through 13 adjoined, by replacing each distinct
prime by the corresponding smallest prime. Therefore the $H$ inside
the square brackets in \eqref{final} may be replaced by
\[
 H_m^-=\frac{R_0+d_m}{W_0}
 \prod_{\substack{\ell=11,13\\\ell\notin\mathcal S,\ \ell\nmid m}}
                 \frac{\ell-1}{\ell-2}.
\]
The factor for each missing prime combines the saving in $W(K)$
and its factor in $C(K)$. Denote the resulting brackets by $E_m$,
using \eqref{U}, \eqref{V} for $U,V$.

For $m$ free of primes in $\mathcal S$ put
\[
 G_m=\frac1m\prod_{\ell\in\mathcal S}\frac{\ell}{\ell-1}
   \prod_{\substack{7<\ell\le Y\\\ell\notin\mathcal S}}
              \left(1-\frac1{(\ell-1)^2}\right)
   \prod_{\ell\mid m,\ \ell>7}\frac{\ell-1}{\ell-2}.
\]
When $(m,N)=1$, the exact factor $W(K)/(mW(b)C(K))$ equals
$G_m$ times $\prod_{\ell\in\mathcal T}((\ell-1)/(\ell-2))^{x_\ell}$
and $\prod_{\ell\mid N,\ \ell>Y}\ell/(\ell-1)$.
This follows prime by prime, since every prime through 7 divides $bN$.
Now set
\begin{align*}
 F_m&=G_m\frac{J^2 c}{c/2+\log(3a/m)}\frac{E_m}{R_0}
     \max_{i=0,1}\frac{R_i}{R_i+d_m},\\
 \alpha&=\frac{\log(R_1/R_0)}{R_1-R_0},\qquad
 b_\ell=\log\frac{\ell-1}{\ell-2}-\alpha\beta_\ell,\qquad
 \lambda_0=\frac1{Y\log Y}.
\end{align*}
We used $L/w\le c/(c/2+\log(3a/m))$ and the monotonicity in
$R$ of $R/(R+d_m)$. Concavity of $\log$ gives
$R_0/R_x\le\exp(-\alpha(R_x-R_0))$. For primes above $Y$ use
$\log(\ell/(\ell-1))\le\lambda_0\log\ell$.

Let $T$ be the sum of $F_m$ for $1\le m\le Y$ free of primes in
$\mathcal S$. For $\ell\in\mathcal T$ let $T_\ell$ be the subsum
over $m$ whose set of distinct prime factors in $\mathcal T$ is
exactly $\{\ell\}$. These subsums are disjoint. Writing
$B=c-\sum_{\ell\in\mathcal S}\log\ell$ and
$B'=\sum_{\ell\mid N,\ \ell>Y}\log\ell$, we have
$B'+\sum_{\mathcal T} x_\ell\log\ell\le B$. By \eqref{final},
\[
 \mathcal E\le
 \left(T-\sum_{\ell\in\mathcal T}T_\ell x_\ell\right)
 \exp\left(\sum_{\ell\in\mathcal T}b_\ell x_\ell+\lambda_0 B'\right).
\]
For any $t>0$ use $v\le t\exp(v/t-1)$ on the first factor.
For any $\lambda\ge\lambda_0$ this yields
\begin{equation}\label{dual}
 \mathcal E\le t\exp\left(\frac Tt-1+\lambda B+
  \sum_{\ell\in\mathcal T}
     \max\{0,b_\ell-T_\ell/t-\lambda\log\ell\}\right).
\end{equation}
In particular no conjecture about the worst factorization of $N$
is needed.

The verifier takes $t=iT/100$ for $i=62,66,\ldots,98$.
Order $(b_\ell-T_\ell/t)/\log\ell$ decreasingly and take the
first ratio for which the cumulative sum of $\log\ell$ exceeds $B$,
using its maximum with $\lambda_0$. If there is no crossing use
$\lambda_0$. The order only selects a valid bound, so approximate
sorting is harmless. All inequalities are checked with 100-bit Arb
balls, including positivity of \eqref{delta} and $H_m^-$.
For each of the $66\cdot32$ cases, the least chosen bound in
\eqref{dual} plus $\epsilon$ is below $.998$. The largest computed
value, rounded up to six places, is $.997976$ on $[94,95]$ for
$\mathcal S=\{3,5,7\}$. Thus the candidates outweigh the failures
throughout this range.

\Needspace{6\baselineskip}
\section{A single modulus for \texorpdfstring{$L\ge320$}{L at least 320}}\label{sec:7}
For $L\ge320$ take the largest power of two $q\le\sqrt N/(3L)$.
It is practical, coprime to $N$, exceeds $\sqrt N/(6L)$ and
satisfies $q^3>N$. By \eqref{gm}, candidates have normalized weight
above $.909$, since $2f\le\sqrt N/(3L)$ and the loss is at most
$1.075/12+1/(36L)+.0001$.

Use $Y=\lfloor4.25L\rfloor$ and $K=qNm$.
For each possible $m$ in \eqref{fail} we have $m\le Y$ and
$X=N/(qm)>\sqrt{2N}$. Set
\[
 w=\log X,\qquad z=X^{1/4}/w^{1.4}.
\]
Use only $G_{1-1.25/w}$ in \eqref{dom} with $J=1$, since now
$-\log(r/X)/w\le2\log(6L)/w<.3$.
All sieve moduli are coprime to $q$. Thus the main coefficient
in \eqref{restricted} equals $1/H$. Use the trivial bound 1 on
the character of the single $q$. By Lemma~\ref{mellin} and
$\log l\le w/2$ the normalized failure weight is at most
\[
 \sum_{\substack{m<\sqrt N/(\sqrt2 q)\\(m,N)=1}}
 \frac{L}{wmW(q)H}
 \left(1.007+\frac{.65}{w}
 +\frac{4.60(w/2+8)U^2}{w^{2.8}H}\right).
\]
Here the summation range ensures $w>L/2$.
With $S$ empty the counting argument of \eqref{U} gives
$U\le2.15/2+z^{-1/2}\e^{2.1}<1.10$, using the unrestricted
odd-prime products checked in the script. Since $H\ge1$ and $w\ge160$,
the parentheses are below $1.025$.

By \eqref{weak}, use $L/w<2$ and
$\log z\ge L/8-1.4\log(L/2)$ first. Then extend the sum of
$W(K)/(mW(q)C(K))$ to all $m$ supported on primes $\le Y$ coprime
to $N$. The local sum at 2 is 2. At $\ell>2$ up to $Y$ it is
$\ell/(\ell-1)$ if $\ell\mid N$, and otherwise it is
\[
 1-\frac1{(\ell-1)^2}
       +\frac{\ell}{\ell-1}\sum_{j\ge1}\ell^{-j}
 =\frac{\ell}{\ell-1}.
\]
Primes of $N$ above $Y$ contribute at most $\exp(L/(Y\log Y))$.
Also $\prod_{\ell\le Y}\ell/(\ell-1)<1.81\log Y$ for $Y\ge1360$,
by Dusart \cite[Theorem 6.12]{D} for $Y>2973$ and direct
multiplication in the script below this. Thus
\[
 \mathcal E\le
 \frac{2.05\cdot1.81\log(4.25L)\exp(1/(4\log(4L)))}
      {L/8-1.4\log(L/2)-.55}<.858.
\]
Indeed $Y\ge4L$. The numerator divided by $L$ decreases, since
both $\log(4.25L)/L$ and the exponential decrease. The denominator
divided by $L$ increases since $\log(L/2)>1$, and the quotient
at 320 is less than $.85715$.
This proves Theorem~\ref{thm:analytic} for $L\ge94$.

\Needspace{6\baselineskip}
\section{A wider average for \texorpdfstring{$79\le L\le94$}{79 to 94}}\label{wide}\label{sec:8}

For smaller $N$ the short interval used above contains too few
moduli for a good error estimate. We use an interval of relative
length $1/10$ and change the scale in the prime sum separately
for each $q$. This avoids the factor $J^2$ in \eqref{final}.
The cost is a Dirichlet polynomial evaluated at the zeros of each
character. A positivity property of the explicit formula allows
us to bound the mean square of these values.

Take intervals $[a,c]$ of length $1/4$ from 79 to 81 and length
one from 81 to 94. In this part put
\[
 k=7/2,\quad \eta=1/10,\quad J=1+\eta,\quad
 Q=\sqrt N/(kL),\quad Y=\lfloor kc/\sqrt2\rfloor,\quad h=95/16.
\]
Take $b$ as before with the range changed to $[680,1360)$. Even
when all three odd primes are present its power of two is at
least 8, so $b$ is practical. Section~\ref{moremod} constructs
$n\ge\delta Q$ distinct practical $q\in[Q,JQ]$ coprime to $N$,
with $q/b$ a product of primes above 64. In particular $4\mid q$
and $q^3>N$. Formula \eqref{gm} gives at least $1-\epsilon$ units
of candidate weight, with
\begin{equation}\label{eps2}
 \epsilon=\frac{J}{kF}
 \left[.5375\left(\frac12-\frac{\log(ka/J)}{c}\right)
                         +\frac{.3}{ka}\right]+.0001,\qquad F=W(b)/2 .
\end{equation}
Indeed $f\le J\sqrt N/(2kLF)$, $J/(4F)\le.275$,
and the removals and smaller terms in \eqref{gm} still cost
less than $.0001$ since $L\ge79$.

\Needspace{4\baselineskip}
\subsection{A mean square at the zeros}
Let $l\ge1$, $B\ge\max(24,\log l)$, and $\chi$ run over all Dirichlet characters modulo $l$,
induced by the primitive $\chi^*$ of conductor $D_\chi$.
Write $\langle\cdot\rangle$ for the mean over $\chi$.
For any nonnegative coefficients $a_q$ define
\[
 P_\chi(t)=\sum_{q\in\Q}a_q\chi(q)(q/Q)^{-it},\qquad
 S=\sum_{\substack{q,q'\in\Q\\q\equiv q'\bmod l\\(q,l)=1}}a_q a_{q'} .
\]
For the nontrivial zeros $1/2+i\gamma$ of $L(s,\chi^*)$ with
multiplicity, we claim that for $1.46\le u\le299.5$
\begin{equation}\label{zeros}
 \left\langle\sum_\gamma \frac{u}{u^2+\gamma^2}
                 |P_\chi(\gamma)|^2\right\rangle
 \le \tfrac12(B+5.1) S .
\end{equation}
The same bound holds for the polynomial 1 with $S=1$.

Here are details of the explicit formula used to prove this.
For $f(t)=uP_\chi(t)\overline{P_\chi(\bar t)}/(u^2+t^2)$ put
$\widehat f(x)=\int_{\mathbb R} f(t)\e^{-itx}\dd t$.
Writing $\kappa$ for the parity of $\chi^*$, one has
\begin{align*}
 \sum_\gamma f(\gamma)
 &=\one_{D_\chi=1}\big(f(i/2)+f(-i/2)\big)\\
 &\quad+\frac1{2\pi}\int_{\mathbb R} f(t)
   \left(\log(D_\chi/\pi)+
       \Re\psi\left(\frac{1/2+\kappa+it}{2}\right)\right)\dd t\\
 &\quad-\frac1\pi\Re\sum_{j\ge2}
       \frac{\Lambda(j)\chi^*(j)}{\sqrt j}\widehat f(\log j).
\end{align*}
Indeed, integrate the logarithmic derivative of
$(D_\chi/\pi)^{(s+\kappa)/2}\Gamma((s+\kappa)/2)L(s,\chi^*)$
against $f((s-1/2)/i)$ between $\Re s=5/4$ and $-1/4$.
The poles at zero and one give the first term. The functional
equation converts the left edge to the conjugate character on the
right. Expand the two Dirichlet series there and move the gamma
and conductor integrals to the central line. For each exponential
in the series move its Fourier integral to the same line.
These shifts are valid by the $O((1+|t|)^{-2})$ decay of $f$ on
the closed strip $|\Im t|\le3/4$ and the horizontal contour
argument in Lemma~\ref{mellin}. The transformed prime series
converges absolutely since the Fourier transform of
$u/(u^2+t^2)$ is $\pi\e^{-u|x|}$. In particular the term for the
ordered pair $(q,q')$ at $\log j$ has Fourier factor
$\pi\exp(-u|\log(jq/q')|)$. The conjugate series gives the complex
conjugate because $f$ is real on the real axis. No evenness of
$f$ is required.

The prime sum including its minus sign is nonpositive after averaging.
In fact each Fourier term has a nonnegative real factor times
$\chi(q)\overline{\chi(q')}\chi^*(p^j)$ for a prime power $p^j$.
If $p\nmid l$, its character mean is nonnegative by orthogonality.
If $p\mid l$, only the characters trivial on the full $p$-part
of $l$ contribute. The sum over those characters is given by
orthogonality modulo $l/p^{v_p(l)}$, with $q,q'$ required to be
units modulo $l$.

For the integral use $\langle |P_\chi(t)|^2\rangle\le S$
on the real axis. The larger of the two real digamma terms is
$\Re\psi(3/4+it/2)$ by the reflection formula, with difference
$\pi/\cosh(\pi t)$. This larger term is bounded below by
$\psi(3/4)>-1.1$ by the digamma series and
$\psi(3/4)=-\gamma_{\rm E}+\pi/2-3\log2$, where
$\gamma_{\rm E}$ is Euler's constant. Replace the integrand multiplier by
$B-\log\pi+1.1+\Re\psi(3/4+it/2)$, which is nonnegative.
The Poisson average of
$\Re\psi(3/4+it/2)$ is $\psi(3/4+u/2)$, as follows also by
integrating the digamma series term by term after subtracting
its value at zero.

The principal pole terms in the mean are at most
$2\sqrt J\,u S/(u^2-1/4)$, since Cauchy's inequality on the
$\ph(l)$ classes gives
$(\sum_{(q,l)=1}a_q)^2\le\ph(l) S$.
The additive constant needed in \eqref{zeros}
is thus at most
\[
 -\log\pi+1.1+\log(3/4+u/2)+
                      \frac{4\sqrt{J}\,u}{u^2-1/4}<5.1
\]
by bounding the two variable terms separately on the intervals
with endpoints $1.46,3,30,100,299.5$.
This proves \eqref{zeros}. By Cauchy's inequality on pairs
$(\chi,\gamma)$ we also have
\begin{equation}\label{zero1}
 \left\langle\sum_\gamma\frac{u}{u^2+\gamma^2}
                 |P_\chi(\gamma)|\right\rangle
 \le \tfrac12(B+5.1)\sqrt S .
\end{equation}

\Needspace{4\baselineskip}
\subsection{Applying the average at variable scales}
Fix $m\le Y$ coprime to $N$ and let
\[
 X=\frac N{Qm},\quad X_q=\frac N{qm},\quad
 w=\log(X/J),\quad y=\frac{2m^2}{(kc)^2},\quad
 \log z=\min(15,L/4-h)-\tfrac14\log m .
\]
Then $w>39$, $\log(yX_q)>33$, and $12<\log z\le15$.
Use \eqref{g} with $d_0=1-1.2/w$ and replace $V_d$ there by
$V_d^*(t)=t^d(1-t^{40})\one_{t\le1}$. In a failure put $t=r/X_q$.
Then $y<t<1$, $1-p/N=t$ and
$v=-\log t/w<2\log(kc)/39<.3$.
Concavity of $\log(1-v)+1.2v$ and $.7\e^{.36}>1$
give $(1-v)\e^{1.2v}\ge1$. Thus
\[
 (1-p/N)\log p\le\frac{L}{w}\Lambda(r)g(r/X_q).
\]
The modified $g$ is still nonnegative, and
\begin{equation}\label{wideP}
 1.00055\cdot 2\int g\le P_m:=
 1.0074+\frac{.62}{a/2+\log(ka/(Jm))}-.916y^2-\frac{1.32}c .
\end{equation}
Indeed the contribution of $G_{d_0}$ in twice the integral is
$1+.6/(w-.6)+2/299$. The cutoff removes at least
$(1-2.93/79)(40/42)y^2$. The other subtraction is as in \eqref{int}.

For $l\le z^2$ apply \eqref{zero1} with $B=2\log z$ and
$a_q=\sqrt{Q/q}$. In the character sum let
\[
 E_\chi(T,g_1)=\sum_{r\ge1}\Lambda(r)\chi(r)g_1(r/T)
       -\one_{\chi\ {\rm principal}}T\int g_1 .
\]
We claim that
\begin{align}
 \left\langle\left|\sum_{q\in\Q}\chi(q) E_\chi(X_q,g)\right|
                         \right\rangle&\le C_m\sqrt{XS},\label{scaled}\\
 C_m&=\big(2.16(1+2.93/a)+1.47y^{1.46}\big)
     \big(\min(30,c/2-2h)-\tfrac12\log m+5.4\big).\nonumber
\end{align}

We use the contour shift in the proof of Lemma~\ref{mellin}
with the present transforms and scales. The bounds for the zeros
and the remaining integral are derived below, since the cutoff and
the ranges of $T$ and $d$ have changed.
For a single kernel $G_d$ at $X_q$ or $V_{d_0}^*$ at $yX_q$,
write $T_q=TQ/q$ for these scales, with $T=X$ or $yX$.
For the primitive character, the zero terms in the contour shift
of Lemma~\ref{mellin}, summed with $\chi(q)$, have the form
$-\sqrt{T}\sum_\gamma K(1/2+i\gamma)T^{i\gamma}P_\chi(\gamma)$.
The reciprocal square root identity there and \eqref{zero1}
bound their mean absolute value by
\[
 \sqrt{TS}\,(B+5.1)\,
   \frac{C}{\pi}\int_0^{\pi/2}\frac{\dd\theta}
       {\sqrt{A^2\cos^2\theta+B_1^2\sin^2\theta}} .
\]
Here $(A,B_1,C)=(d+1/2,299.5,300+d)$ for $G_d$ and
$(d_0+1/2,d_0+40.5,40)$ for $V_{d_0}^*$.
The integral is $\pi/(2\operatorname{AGM}(A,B_1))$.
Indeed, writing it as
$\int_0^\infty\dd x/\sqrt{(x^2+A^2)(x^2+B_1^2)}$ and using
$t=(x-AB_1/x)/2$ shows invariance under replacement by the
arithmetic and geometric means. Four iterations, taking the
smaller iterate, bound the coefficient by $2.16$ for $G_d$ and
$1.47$ for $V_{d_0}^*$. Use the triples $(1.46,299.5,302)$,
$(2.5,299.5,311)$, $(1.46,41.46,40)$, splitting at $d=2$.

For completeness, secondary terms may be estimated separately
for each $q$. The residue at zero has magnitude below 2.
The remaining line in Lemma~\ref{mellin} costs
$10^5(1+B)/\sqrt{T_q}<1$ per kernel, using $\log T_q>33$
and $B\le30$. The same bound on the Mellin transform on this line
holds for the modified kernels, since $d_0>.96$.
For a prime dividing $l$ its deleted powers contribute at most
$4\log p$ by geometric summation on the two sides of $T_q$.
Thus for the full expression \eqref{g} the secondary cost is below
$260n'$ in the sum, where $n'$ counts $q$ coprime to $l$.
Since $n'\le n\le1+\eta Q/b$, $X/Q=(kL)^2/m$, $m\le232$ and
$S\ge n'/J$ by the diagonal, we have
$260n'\le260\sqrt{Jn/X}\sqrt{XS}<.3\sqrt{XS}$ if $n'>0$.
The case $n'=0$ is trivial. This cost is covered by increasing
$5.1$ to $5.4$. The factor $y^{d_0+1/2}$ from the cutoff is at
most $y^{1.46}$, which proves \eqref{scaled}.

\Needspace{4\baselineskip}
\subsection{Spacing and the normalized error}
Define
\[
 R=210\!\!\prod_{\ell\in\{11,13\},\,\ell\mid N}\ell,\qquad
 \rho_R=\sqrt{\ph(R)/R},\qquad n_0=\sum_{q\in\Q}Q/q\ge n/J.
\]
For the sieve moduli $l=[d,e]$ we have $(l,Rb)=1$, and
$(q/b,R)=1$ for every $q$. For a fixed class modulo $l$, the
possible $q/b$ correspond to integers in an interval of length
$t=\eta Q/(bl)$, in a translate of the reduced classes modulo $R$.
Indeed $q/b$ has the form $v+lj$, and invertibility of $l\bmod R$
makes this a translate condition on $j$.

If there are $D$ such integers then
$\sqrt D\le1+\rho_R\sqrt t$. To verify this, list the $s=\ph(R)$
units $u_i$ in increasing order and extend periodically by
$u_{i+s}=u_i+R$. For $1\le j<s$ the script checks
\[
 \sqrt{j+1}\le 1+\sqrt{\frac{s}R\min_i(u_{i+j}-u_i)}.
\]
The case $j=0$ is equality. Adding $s$ to $j$ adds $s$ under
both roots, preserving the inequality. This proves the bound
with $j=D-1$. Cauchy's inequality in each class now gives
\[
 \sqrt S\le\sqrt{n_0}\left(1+\rho_R\sqrt{\eta Q/(bl)}\right).
\]

Use exactly the Selberg square of Section~\ref{sec:3}, with $K=bNm$.
The construction below gives
$\prod_{\ell\mid q,\ell\nmid K}(1+1/(\ell(\ell-2)))<1.00055$,
so use this constant in place of $1.0001$ in \eqref{restricted}.
Each principal term carries $X_q=N/(qm)$, so the factor
$\sum W(q)/q$ cancels on division by $\mathcal H$. For the
error before multiplication by $L/w$, \eqref{scaled} gives
\[
 C_m\sqrt{Xn_0}\,\frac{z^2}{H^2}
   \left(U^2+\rho_R\frac Vz\sqrt{\frac{\eta Q}{b}}\right).
\]
Use $\mathcal H\ge NW(b)n_0/(2Q)$ and
$z\le \exp(L/4-h)m^{-1/4}$. We obtain
\begin{equation}\label{widebound}
 \mathcal E\le\sum_{\substack{m\le Y\\(m,N)=1}}
 \frac{L}{wmW(b)H}
 \left[P_m+\frac{2C_m\e^{-2h}\sqrt J}{\sqrt\delta H}
       \left(U^2+\rho_R V\e^h m^{1/4}\sqrt{\frac{\eta}{bka}}\right)
 \right].
\end{equation}

\Needspace{6\baselineskip}
\section{A finite recurrence for the sieve denominator}\label{sec:9}
The following bounds hold uniformly for all the possible $K$.
Write $H_K(x)$ for the sum defining $H$ with cutoff $x$.
For $12\le\log x\le15$ we shall use
\begin{equation}\label{sharp}
 H_K(x)\ge\frac{C(K)}{W(K)}
 \left(\log x+2.46+
        \sum_{\substack{7<p\le127\\p\mid K}}\frac{\log p}{p-1}\right).
\end{equation}
Here $210\mid K$, $Y\ge127$, and $C(K)$ uses the current $Y$.
The refinement over \eqref{H} comes from keeping an interval
for the error when each new prime is either included or excluded.

Set
\[
 s_0=\frac{210/48}{1.00011\prod_{7<p\le10000}(1+1/(p(p-2)))},
 \qquad
 D_K(x)=s_0 H_K(x)\prod_{p\mid K,\ p>7}\frac{p-1}{p-2}.
\]
Then $D_K(x)\le H_K(x)W(K)/C(K)$ by comparison of Euler factors.
In fact the tail product above 10000 is below $1.00011$ by summing
$1/(j(j-2))$ over all integers $j>10000$.
For $p>7$ with $p\nmid K$,
\[
 H_K(x)=H_{Kp}(x)+\frac{H_{Kp}(x/p)}{p-2},
 \quad
 D_{Kp}(x)=D_K(x)+\frac{D_K(x)-D_{Kp}(x/p)}{p-2}.
\]
In particular $D_{Kp}(x)\ge D_K(x)$ since $H_{Kp}$ is
nondecreasing. We may omit all prime divisors above 127 for
the lower bound on $D_K$.

For products $K$ of 210 and a subset of the primes $7<p\le127$
write
\[
 B_K=2.546+\sum_{p\mid K,\ p>7}\frac{\log p}{p-1},
 \qquad E_K(v)=D_K(\e^v)-v-B_K.
\]
The initial constant is just a chosen center for the enclosures.
The preceding identity gives the exact recursion
\begin{equation}\label{recurH}
 E_{Kp}(v)=E_K(v)+
       \frac{E_K(v)-E_{Kp}(v-\log p)}{p-2}.
\end{equation}
Use the 3000 closed cells $[i/200,(i+1)/200]$ for $0\le i<3000$.
The initial lower and upper bounds come from monotonicity of
$H_{210}$, evaluating the sum at the two endpoints and using
the opposite endpoint for $-v$. For negative $v$ the exact error
is $-v-B_K$.

Process the primes in increasing order. In each cell let $[l,u]$
be the old enclosure and let $[l',u']$ contain the new error for
$v-\log p$. Its two possible cells have indices
$i-\lceil200\log p\rceil$ and the following integer. They are
earlier cells, so we can process $i$ in increasing order.
For the negative part bound $B_{Kp}$ below by
$2.546+\log p/(p-1)$ and above by including all primes through $p$
above 7. The update is
\[
 \left[l+\min(0,(l-u')/(p-2)),\
       u+\max(0,(u-l')/(p-2))\right].
\]
It covers both choices for divisibility by $p$.
The smallest final lower endpoint plus $2.546$ for $i\ge2400$
exceeds $2.46460$. This proves \eqref{sharp}.

\Needspace{4\baselineskip}
\subsection{A second lower bound for the error term}
Let $p_*$ be the first prime for which the primorial exceeds
$\e^c\,2Y\prod_{\ell\in\mathcal P}\ell$ and let
$W_0=\prod_{p<p_*}p/(p-1)$. Write
$\mathcal O=\{p\in\{11,13\}:p\nmid Nm\}$.
Adjoining 11 and 13 to $K$ gives a radical at most the above
primorial budget. Thus $K$ has at most as many distinct primes as
\[
 K'=\prod_{\substack{p<p_*\\p\notin\mathcal O}}p .
\]
Replacing a forbidden prime $r$ by a smaller available prime $p$
can only decrease $H$. Indeed in the difference of the two sums
the allowed terms containing $r$ inject into those containing $p$
by replacing $r$ with $p$, which decreases the argument and
increases the weight. Adding forbidden primes also decreases $H$.
Thus $H_K(z)\ge H_{K'}(z)$. With $A=\min(15,a/4-h)$ use
\eqref{sharp} for $K'$ to obtain
\begin{equation}\label{wideHmin}
 H_m^-=
 \frac{A-\tfrac14\log m+2.46+
   \displaystyle\sum_{\substack{7<p<p_*\\ p\le127,\ p\notin\mathcal O}}
                  \frac{\log p}{p-1}}{W_0}
          \prod_{p\in\mathcal O}\frac{p-1}{p-2}
 \le H .
\end{equation}
Here $13<p_*\le Y$ in every interval.

\Needspace{4\baselineskip}
\subsection{Direct bounds for the two weight sums}
The expansion of $zU$ in Section~\ref{sec:4} is positive. For $V$ use
$\sqrt{(d,e)}=\sum_{f\mid(d,e)}\prod_{p\mid f}(\sqrt p-1)$
for squarefree $d,e$. With
\[
 a(j)=h_0(j)\prod_{p\mid j}(1+(p-1)/\sqrt p),\qquad
 b(f)=\prod_{p\mid f}(\sqrt p-1)
                        \left(\frac{p-1}{p-1+\sqrt p}\right)^2
\]
we obtain
\[
 zV=\sum_f b(f)
             \left(\sum_{\substack{j\in\mathcal D\\f\mid j}}a(j)\right)^2 .
\]
Indeed insert the divisor sum into $1/\sqrt{[d,e]}$ and expand
$\lambda_d,\lambda_e$. Requiring $f\mid d\mid j$ supplies the
ratio $(p-1)/(p-1+\sqrt p)$ at each $p\mid f$.
Both expansions can therefore use the larger set of squarefree
integers coprime to $R$ instead of $K$. Direct upper bounds are
\[
\begin{array}{c|rrrr}
 R &210&2310&2730&30030\\ \hline
 U&.237&.214&.218&.196\\
 V&.333&.254&.267&.204
\end{array}
\]
The program \texttt{sieve-table.cpp} checks every integer cutoff
from 22026 to $\lfloor\e^{15}\rfloor=3269017$. Between consecutive
integers the numerators are constant. It maintains for each $f$
the sum of $a(j)$ over multiples and updates its square by
$2xy+y^2$ when the total changes from $x$ to $x+y$.

All $a(j),b(f)$ and the terms of $zU$ are rounded up in units of
$10^{-9}$, using the enclosing consecutive multiples of $10^{-6}$
for square roots. For the $H_{210}$ calculation the summands
are rounded down in units of $10^{-14}$ and the upper bound adds
one unit per integer. To check the integer sizes, put $S_0=10^9$.
All contributing indices have at most five distinct prime factors,
each at least 11. The stored $a(j)$ is at most $5S_0/\sqrt j$
and the stored $b(f)$ at most $2S_0\sqrt f$. Indeed the exact local factors for $a$ after multiplication
by $\sqrt p$ are $(p-1+\sqrt p)/(p-2)$, decreasing with $p$.
The product for $11,13,17,19,23$ is below $4.73$.
Root enclosure and rounding add less than $.00001$ per normalized
local factor or product. For $b$ each local factor divided by
$\sqrt p$ is below one before rounding and likewise increases
by less than $.00001$. Indeed a ceiling at a multiplication costs
at most $\sqrt{3269017}/S_0$ after normalizing $a$, and at most
$1/S_0$ after normalizing $b$. The sum of stored $a(j)$ over
multiples of $f$ is at most $10S_0\sqrt z/f$ by summing $j^{-1/2}$.
Hence the accumulator for $zV$ is at most
$200zS_0^3\sum_{f\ge1}f^{-3/2}<600zS_0^3<2^{128}$.
The program checks $zV<z$ in scaled units before multiplying by
1000 for the last upward rounding. For the 64-bit unsigned sums
use $j h_0(j)\le\prod_{p=11,13,17,19,23}p/(p-2)<3$, whence
$H_{210}(z)\le3(1+\log z)$ and $zU\le3z$ before rounding.
The largest possible denominator in the root calculation is
bounded by $10^6(3269017)^2<2^{64}$.

\Needspace{6\baselineskip}
\section{Counting moduli in the wider interval}\label{moremod}\label{sec:10}
We give the details of the family used in \eqref{widebound}.
For $1\le j\le5$ take increasing indices
$12\le i_1<\cdots<i_j\le41$. Use
\[
 u=b p_1\cdots p_j,\quad 2^{i_r/2}<p_r\le2^{(i_r+1)/2},
 \qquad
 2^{(i_r+1)/2}\le2b\,2^{(i_1+\cdots+i_{r-1})/2}.
\]
All primes chosen must avoid $N$. Write $u_0=b\,2^{\sum i_r/2}$,
$u_1=2^{j/2}u_0$, $Q_-=\e^{a/2}/(ka)$, $Q_+=\e^{c/2}/(kc)$.
Retain the tuple only when
\[
 2u_0^2>JQ_+,\qquad Q_-/u_1>\max(2^{12},2^{(i_j+1)/2}).
\]
Append a prime $P\nmid N$ from $(Q/u,JQ/u]$. As in
Section~\ref{sec:5} every resulting $q=uP$ is practical and the choices
are unique. The log of the correction factor in the principal
sieve coefficient is at most
\[
 \sum_{i\ge12}\frac{2^{-i}}{1-2/64}
            +\frac1{4096\cdot4094}<\log(1.00055).
\]

\Needspace{4\baselineskip}
\subsection{The last prime}
For every tuple the program obtains a number $d$ such that
the number of permitted last primes is at least $dQ/u$.
Write $v=Q/u$. For $v\ge2^{27}$ use
\cite[Theorem 5.2]{D} at both endpoints with coefficient $.05$,
since $2^{27}>122568683$. The loss relative to $v$ in the
$\vartheta$ difference, after primes dividing $N$ are removed,
is at most
\[
 .05\left(\frac1{\log^2 v}+\frac{1.1}{\log^2(1.1v)}\right)+
             \frac{94}v<.0003 .
\]
Thus the count is at least $(\eta-.0003)v/\log(Jv)$.

For $2^i\le v<2^{i+1}$, $12\le i<27$, the program
\texttt{last-table.cpp} uses the sieve of Eratosthenes.
It starts at $x=2^i$ and then visits successive primes up to the
end of the interval. Let $x'$ be the next prime or $2^{i+1}$,
whichever is smaller. For $x\le v<x'$ the quotient of the count
by $v$ is at least
\[
 \frac{\max\left(0,\pi(Jx)-\pi(x)-
                    \left\lfloor 94000/(693i)\right\rfloor\right)}{x'},
\]
because $\log2>.693$. Let $d_i$ be the minimum rounded down to
multiples of $10^{-9}$. Use
\[
 d=\frac{\min\left(\{\eta-.0003\}\cup
            \{i(\log2)d_i:\ [2^i,2^{i+1}]\text{ meets }
                  [Q_-/u_1,Q_+/u_0]\}\right)}{\log(JQ_+/u_0)},
\]
where the indexed terms range only over the tabulated bins.
A bin touching only at its excluded right endpoint may be dropped.

\Needspace{4\baselineskip}
\subsection{Exclusions from the earlier bins}
Let $M_i$ be the sum of reciprocals of all primes in bin
$(2^{i/2},2^{(i+1)/2}]$, without excluding divisors of $N$.
For each retained tuple put $w=d\prod_r M_{i_r}$.
Write $T=\sum w$ over tuples and $L_i=\sum w/M_i$ over those
using $i$. By a union bound over excluded primes,
\[
 \frac{bn}{Q}\ge T-\sum_{i=12}^{41}
       \sum_{\substack{p\ {\rm in\ bin}\ i\\p\mid N}}\frac{L_i}{p}.
\]
In each bin at most 23 primes can divide $N$, since $N\le\e^{94}$
and $p>64$. Replacing them by the same number of smallest primes
in their bin increases the loss and decreases their total log cost.
For any $\lambda\ge0$ a valid value of $\delta$ is therefore
\[
 \delta=\frac1b\left(T-\lambda c-
   \sum_{i=12}^{41}\sum_{p\ {\rm among\ first\ 23\ in\ bin}\ i}
                \max(0,L_i/p-\lambda\log p)\right).
\]
The program chooses a crossing ratio as for \eqref{dual},
with floor zero and budget $c$, verifying $\delta>0$ each time.

\Needspace{6\baselineskip}
\section{Completion of the estimate for \texorpdfstring{$79\le L\le94$}{79 to 94}}\label{sec:11}
To make the arithmetic reproducible, we specify all replacements
in Section~\ref{sec:6}. Use $A=\min(15,a/4-h)$, $B_*=2.46$ and
$\beta_p=\one_{7<p\le127}\log p/(p-1)$ in $R_0,R_1,R_x,d_m$.
The denominator bound is now \eqref{sharp}. Take $E_m$ to
be the brackets in \eqref{widebound} with \eqref{wideHmin} used
for the inner $H$ and the tabulated bounds for $U,V$. Replace
$J^2c/(c/2+\log(3a/m))$ in $F_m$ by
\[
 \frac{c}{c/2+\log(ka/(Jm))},
\]
an upper bound for $L/w$ since $ka>Jm$. Everything else in
\eqref{dual}, including the exact product $G_m$, is unchanged.

The script \texttt{check-wide.py} verifies all 32 sets
$\mathcal S$ for each of the 21 intervals. The largest upper
bound in \eqref{dual} plus \eqref{eps2}, rounded up to six places,
is $.997597$ on $[79,79.25]$ with
$\mathcal S=\{3,5,7,11,13\}$. Thus the weight of the failures
is strictly below the weight of the candidates. This proves the
result for $79\le L\le94$.

\Needspace{6\baselineskip}
\section{Weighted families for \texorpdfstring{$68\le L\le79$}{68 to 79}}\label{finalpart}\label{sec:12}
We now use an odd prime through 61 that does not divide $N$
in the initial practical divisor whenever one exists. We balance the total weight across
48 short intervals of moduli, since the larger moduli eliminate
more possible values of $m$ in \eqref{fail}. We also taper the
Selberg weights. This reduces their absolute sums while preserving
most of the main denominator.

Use $[a,c]$ of length $1/16$ from 68 to 69, $1/4$ from 69 to 71,
and 1 from 71 to 79. In Sections~\ref{sec:12}--\ref{sec:15} write
\[
 k=7/2,\ \ h=35/8,\ \ r_+=1.01,\ \ r_-=1.00999999,\ \ 
 J=r_+^{48}<1.62,\ \ \eta=J-1,\ \ D=kr_+c.
\]
Let $B$ be the product of the primes in $\{3,5,7\}$ missing from
$N$. If this product is 1, take $B$ instead to be the least prime
in $[11,61]$ missing from $N$, retaining 1 if none is missing.
Let $b$ be the unique power of two times $B$ in $[1024,2048)$.
Its power of two is at least 16 if $B\mid105$, and at least 32
if $B$ is a prime in $[11,61]$. Thus $b$ is practical.
Set $\tau=1.025$ if some odd prime through 29 is missing from $N$,
and $\tau=1$ otherwise. In the former case
$\sigma(b)/b\ge2.05$, as is checked directly for these few bases.
Since $\sigma(n)/n$ is nondecreasing under divisibility, the
failed prime in \eqref{fail} satisfies $r>2\tau qm$ whenever
$b\mid q$. For $\tau=1$ we use practicality of $qm$ at this step.

\Needspace{4\baselineskip}
\subsection{The bands and their mass}
Define $x_0=700000000$ and $x_{i+1}=\lfloor r_+ x_i\rfloor$,
stopping at the first value at least $1160000000000$. Then
$r_-<x_{i+1}/x_i\le r_+$. Choose $i$ so that
\[
 x_i\le\frac{\sqrt N}{kLb}<x_{i+1},\qquad Q=b x_i,\qquad
              kL\le\sqrt N/Q\le D .
\]
For $j=0,\ldots,47$ use moduli $q=bt$ with
$x_{i+j}<t\le x_{i+j+1}$. Thus $r_-^j<q/Q\le r_+^{j+1}$.
Take $t=2^v p_1\cdots p_s$, $0\le v\le6$,
with one or more strictly increasing primes above 61. At each
step the next prime is at most 2048 times the current partial
product of $t$. Thus $q$ is practical by successive multiplication.
We also require $(t,N)=1$. We have $q^3>N$ since
$q\ge\sqrt N/D$ and $D\le280$.

The program \texttt{grid-density.cpp} counts the possibilities
before imposing $(t,N)=1$, in each of the 745 intervals $(x,y]$.
It gives the count $n$ and the 20 largest counts $c_1,\ldots,c_{20}$
of divisibility by individual primes above 61, in decreasing order.
At a prefix $u$ it counts the possible last primes in
\[
        (\max(x/u,p_{\rm last}),\ \min(y/u,2048u)]
\]
using the prime counting table, initially with $p_{\rm last}=61$.
It also recurses on every possible next prime $p$ with
$p^2\le y/u$ and $p\le2048u$. This includes every choice having
a further prime. Each last-prime interval contributes its length
in prime indices to the counts of the prefix primes. Adding one
at the start and subtracting one just after the end of the index
interval, then taking cumulative sums, accounts for the last
primes themselves. The necessary primes are at most $\sqrt{2048y}$.
The sieve and the counts use integers. In particular
$2048y<2^{52}$ and the counts are bounded by $y$.

Let $\mathcal S$ be the primes known to divide $N$ among a fixed
initial segment of the odd primes ending at or below 61. At most
\[
     d=\left\lfloor\frac{c-\sum_{p\in\mathcal S}\log p}{\log67}\right\rfloor
          \le18
\]
prime divisors of $N$ can exceed 61. Hence each band retains at
least $n-\sum_{e\le d}c_e$ choices. Use
\[
 \delta=\frac{48}b\min_{(x,y]}
                    \frac{n-\sum_{e\le d}c_e}{y}.
\]
The minimum covers the 48 bands for every possible starting index
$i$ on $[a,c]$. The script checks the endpoints of the grid and
$\delta>0$. In each band choose numbers $0\le\xi_q\le1$ with
$\sum_q \xi_q Q/q=\delta Q/48$. This is possible by the definition
of $\delta$, since $Q/q\ge Q/(by)$ there.
Multiply all candidate and failure weights for $q$ by
$\xi_q W(b)/W(q)$. Their new unit is
\[
 \mathcal H=\frac{NW(b)}{2Q}\,n_0,\qquad
 n_0=\sum_q\xi_q Q/q=\delta Q .
\]

\Needspace{4\baselineskip}
\subsection{A sharper lower bound for candidates}
Put $F=W(b)/2$, $\beta_p=\one_{7<p\le251}\log p/(p-1)$,
and $\bar r=48^{-1}\sum_{j=1}^{48}r_+^j$. The total normalized
candidate weight is at least $1-\epsilon$ with
\begin{equation}\label{newlower}
 \epsilon=\frac{\bar r}{kF}
 \left[.5375\left(\frac12-
   \frac{\log(ka/J)+\log2+\sum_{p\mid b}\beta_p}{c}\right)
            -\frac{1.0355}{c}\right]+.0001 .
\end{equation}
Here we use the last inequality on page~8 of the preprint
version of \cite{GM}, for $\psi^{(1)}$ before the removal of
prime powers in the proof of (4.2). For $f=\ph(q)$ and the absolute cyclotomic discriminant
$\Delta$, it bounds the deficit from $N/(2f)$ in the weighted
prime-power sum by
\[
 (.5375(\sqrt N+2)+1/N)\frac{\log\Delta}{f}
       +\sqrt N(5.4/f-1.0355)+L-2.4+8/f .
\]
The cyclotomic discriminant gives
$\log\Delta/f\le\log q-\sum_{p\mid q}\log p/(p-1)$.
For this upper bound alone one can take the discriminant of the
power basis. Evaluate the derivative of
$\Phi_q(X)=\prod_{d\mid q}(X^{q/d}-1)^{\mu(d)}$
at a primitive root $\zeta_q$ and multiply over the conjugates.
The factor indexed by $d>1$ uses the absolute norm
$\Phi_d(1)^{f/\ph(d)}$, with $\Phi_d(1)=p$ for $d$ a prime power
$p^j$ and 1 otherwise. This last identity follows by induction from
$\prod_{d\mid n,\,d>1}\Phi_d(1)=n$.

The product of the first eight primes above 61 exceeds the last
grid endpoint, so $q$ has at most 11 distinct prime factors.
For unramified squares the bases occupy at most $2^{12}$ classes
modulo $q$ by the Chinese remainder theorem and the bound of four
square roots of a unit modulo a power of two. For powers of
exponent at least three each base contributes at most $L$.
Including ramified powers and the earlier removals, the cost is
at most
\[
 L\left(2^{12}(\sqrt N/q+1)+N^{1/3}+11+N^{.3}+1\right).
\]
After multiplication by $2f/N$, this cost and all terms of the
deficit other than $\sqrt N(.5375\log\Delta/f-1.0355)$ sum to
less than $.0001$. Indeed $2f/\sqrt N\le J/(kL)$,
$\sqrt N/q\le280$, $L\in[68,79]$, and the term with $5.4/f$
costs $10.8/\sqrt N$. Finally use
$2f/\sqrt N\le(q/Q)/(kLF)$ and $\log q\le L/2-\log(ka/J)$.
The mean of $q/Q$ in the balanced weights is at most $\bar r$.
This proves \eqref{newlower}.

\Needspace{6\baselineskip}
\section{The upper weight on failures}\label{newweight}\label{sec:13}
Fix $1\le m\le Y=\lfloor D/\sqrt{2\tau}\rfloor$ coprime to $N$.
Larger $m$ cannot occur. Define
\[
 X=N/(Qm),\qquad X_q=N/(qm),\quad w_q=\log X_q,\quad
 w_m=a/2+\log(ka/(Jm))>33,
\]
\[
 y_0=2\tau m^2/D^2,\qquad y_q=y_0(q/Q)^2,\qquad
 y_j^-=y_0r_-^{2j},\qquad y^+=\min(1,y_0J^2).
\]
A failure in band $j$ satisfies $1>t=r/X_q>y_q\ge y_j^-$.
Use only $q$ with $y_q<1$. Let $I_m$ consist of the band indices
with $y_j^-<1$ and let $s_m=|I_m|/48$.

For $d=1$ and $d=1-2.5/w_m$ form the function on the right
of \eqref{g} with $d_0=d$, $y=y_q$, and $V_d$ replaced by
$V_d^*$ of Section~\ref{sec:8}. Let $g_q$ be their convex combination with
weights $.6$ and $.4$, respectively. Then $g_q\ge0$ as before and
\[
        (1-p/N)\log p\le (L/w_q)\Lambda(r)g_q(t).
\]
Indeed $v=-\log(t)/w_m$ is less than $.3$. With $s=\log(D/m)$
one has $s<5.64$, $w_m\ge33+s$ and $-\log t\le 2s-\log2$.
Now $(1-v)(.6+.4\e^{2.5v})\ge1$ on $[0,.3]$.
Its derivative is $-.6+(.6-v)\e^{2.5v}$, nonnegative there
by checking the endpoints and the single maximum of the last term.
Use $w_q\ge w_m$, $\log r=w_q+\log t$ and the upper
Taylor bound for $\log(1-t)$ as in \eqref{dom}.

Write
\begin{align*}
 \nu_m(u)&=\max_{\ell\in\{a,c\}}
        \frac{\ell}{\ell/2+\log(ka/(mu))},\\
 P_m&=\frac1{48}\sum_{j\in I_m}\nu_m(r_+^{j+1})
 \left(1.008+\frac{.52}{w_m}-.91(y_j^-)^2-\frac{1.32}c\right).
\end{align*}
The ratio $L/w_q$ is bounded by $\nu_m(u)$ whenever $q/Q\le u$,
by monotonicity after replacing $kL$ inside the logarithm by $ka$.
For $q$ in band $j$,
\begin{equation}\label{newint}
 1.00118\cdot 2\int_0^\infty g_q(t)\dd t
 \le 1.008+\frac{.52}{w_m}-.91(y_j^-)^2-\frac{1.32}{c}.
\end{equation}
The two leading kernels contribute
$1+.5/(w_m-1.25)+2/299$ before multiplication by $1.00118$.
After subtracting $.52/w_m$ the scaled expression is at most
\[
 1.00118(1+2/299)+
 \frac{\max\{0,1.00118\cdot .5\cdot33/31.75-.52\}}{33}<1.008 .
\]
The two subtractions save at least
$\sum_{i=1}^{10}2/(i(i+2)c)>1.32/c$ and
$(1-2.93/68)(40/42)y_q^2>.91y_q^2$, respectively.

\Needspace{4\baselineskip}
\subsection{The remainder estimate}
Choose
\begin{align*}
 h_m&=\min\{h+.6\max(0,\log(2/P_m)),\ a/4-\tfrac14\log m-11.0625\},\\
 Z_m(\ell)&=\min(14,\ell/4-h_m)-\tfrac14\log m,\quad
 z=\exp(Z_m(L)),\\
 C_m&=\big(2.17(1+2.93/a)+1.47(y^+)^{1.42}\big)(2Z_m(c)+4)+.7 .
\end{align*}
The formula and the script give $11<\log z\le14$. We require a version of
\eqref{scaled} for $l\le z^2$. Put
$\alpha_q=\xi_q W(b)L/(W(q)w_q\nu_m(J))$ on the retained moduli,
and zero otherwise. Then $0\le\alpha_q\le\xi_q$. Define
\[
 S_m(l)=
 \sum_{\substack{q\equiv q'\bmod l\\(q,l)=1}}
       \alpha_q\alpha_{q'} Q/\sqrt{qq'} .
\]
With $E_\chi$ as in Section~\ref{sec:8} we have
\begin{equation}\label{newchar}
 \left\langle\left|\sum_q\alpha_q\chi(q)E_\chi(X_q,g_q)\right|\right\rangle
           \le C_m\sqrt{X S_m(l)} .
\end{equation}

Repeat the proof of \eqref{zeros} and \eqref{zero1} with
$B'=2\log z\ge\log l$. Although $B'$ may be below 24, we have
$B'>22$ and hence $B'-\log\pi+\Re\psi(3/4+it/2)>0$.
This allows us to omit the added $1.1$ and to replace $5.1$ by 4
for $1.42\le u\le299.5$. Indeed, bound
\[
 -\log\pi+\log(3/4+u/2)+4\sqrt{1.62}\,u/(u^2-1/4)
\]
by the separate maxima on intervals cut at $2,3,10,50,100$ and $200$.
For the $G$ kernels
the polynomial coefficients are $\alpha_q\sqrt{Q/q}$.
For $V_d^*$ the scale $y_qX_q$ is proportional to $q$.
Its phase reverses the frequency of the polynomial, which preserves
the nonnegativity of the Fourier factors in Section~\ref{sec:8}. Its
coefficients acquire the extra factor $y_q^{d+1/2}\le(y^+)^{1.42}$.
In either case the ratio of largest to smallest scale is at most $J$,
as needed for the pole contributions. The AGM bounds follow with
five iterations using $(1.42,299.5,302)$, $(2.5,299.5,311)$ and
$(1.42,41.42,40)$ in the notation of Section~\ref{sec:8}.

For each scale $T_q$ one has $\log T_q>28$ since
$y_qX_q\ge 2ka\sqrt N/D^2$ and $X_q\ge y_qX_q$ on the retained set.
As $d>.92$, the Mellin bounds of Lemma~\ref{mellin} on the remaining
line still hold, giving $10^5(1+28)\e^{-14}<3$ per kernel.
The residue costs at most 2, and omitted powers at most $4\log l$
by geometric summation. Including all coefficients costs at most
260 per modulus. With $n'\le1+\eta Q/b$ the number of moduli,
Cauchy's inequality and the diagonal in $S_m(l)$ give
\[
 260\sum_{(q,l)=1}\alpha_q
 \le260\sqrt{J n'/X}\sqrt{X S_m(l)}<.7\sqrt{X S_m(l)}
\]
when $S_m(l)>0$, by $X/Q\ge(ka)^2/m$ and $m\le198$.
This proves \eqref{newchar}, including the trivial zero case.

\Needspace{6\baselineskip}
\section{Tapered Selberg weights and spacing}\label{tapersec}\label{sec:14}
Use $K=bNm$, $\mathcal D$ and $h_0$ as in Section~\ref{sec:3}. Put
\[
 f_j=1-j/z,\qquad H_i=\sum_{j\in\mathcal D}h_0(j)f_j^i\quad (i=1,2),
 \qquad H_* =2H_1-H_2=\sum_{j\in\mathcal D}h_0(j)(1-j^2/z^2).
\]
Replace $\lambda_d$ by
\[
 \lambda_d=\frac{\mu(d)\ph(d)}{H_1}
                  \sum_{\substack{j\in\mathcal D\\d\mid j}}h_0(j)f_j .
\]
Again $\lambda_1=1$. The principal coefficient on the left of
\eqref{restricted} is now at most
\begin{equation}\label{taperprincipal}
          1.00118\,\frac{W(q)}{W(b)}\frac{H_2}{H_1^2}
       \le 1.00118\,\frac{W(q)}{W(b)H_*}.
\end{equation}
Indeed in the expansion there, replace $R_q(z/j)$ by
$\sum_t h_0(t) f_{jt}$ over the same divisors of $\operatorname{rad}(q)$.
By Cauchy's inequality its square is bounded by
$R_q(\infty)\sum_t h_0(t) f_{jt}^2$. Every member of
$\mathcal D$ occurs exactly once as $jt$ in the resulting sum,
by separating its primes dividing $q$. In $R_q(\infty)$ the
excess over the $W$ ratio is bounded by the product of
$1+1/(p(p-2))$ for the first seven primes above 61, below $1.00118$.
The last inequality uses $H_1^2-H_2H_*=(H_1-H_2)^2$.

Define $U,V$ as in Section~\ref{sec:3} with $H$ replaced by $H_1$. Then
\[
 U=\frac1z\sum_{j\in\mathcal D} jh_0(j)f_j=H_1-H_2,\qquad
 V=\frac1z\sum_s b(s)
       \left(\sum_{\substack{j\in\mathcal D\\s\mid j}}a(j)f_j\right)^2
\]
with $a(j),b(s)$ from Section~\ref{sec:9}. In particular $H_2=H_*-2U$.

\Needspace{4\baselineskip}
\subsection{A refinement of spacing}
All moduli $l=[d,e]$ here are coprime to $K$. Use an odd divisor
$R$ of $bN$ from
\[
               105,\quad1155,\quad1365,\quad15015,\quad255255,\quad4849845 .
\]
All $q/b$ are units modulo $R$, including those for which $q/b$ is
even. Put $\rho_R=\sqrt{\ph(R)/R}$ and $T=\eta Q/(bl)$.
If a residue class modulo $l$ contains $D'$ moduli, the translate
argument of Section~\ref{sec:8} now gives
\[
                   \sqrt{D'}\le .84+\rho_R\sqrt T\qquad(D'\ge2).
\]
For clarity, write $u_i$ for the ordered units modulo $R$ extended
periodically, and $s=\ph(R)$. As before, it suffices to test
$\sqrt{j+1}\le .84+\sqrt{(s/R)\min_i(u_{i+j}-u_i)}$
for $1\le j<s$. The cases $j$ a positive multiple of $s$ follow
from $\sqrt{s+1}-\sqrt s<.84$ and periodicity. For fast verification
put $E=\max_i(iR-su_i)-\min_i(iR-su_i)$ over one period.
Since $s(u_{i+j}-u_i)\ge jR-E$, all further tests follow once
$E/R\le1.68\sqrt{j+1}-1.7056$.

As $l\le z^2$ and $Q\ge\sqrt N/D$, we have
$T\ge\eta\sqrt m\,\e^{2h_m}/(bD)$. Define
\[
 \Delta_m=\min\big(.16,\rho_R\e^{h_m}m^{1/4}\sqrt{\eta/(bD)}\big).
\]
Thus $\sqrt{D'}\le 1-\Delta_m+\rho_R\sqrt T$ even for a singleton.
Cauchy's inequality in each residue class, with
$\sum\alpha_q^2 Q/q\le s_m n_0$, gives
\[
 \sqrt{S_m(l)}\le \sqrt{s_m n_0}
             (1-\Delta_m+\rho_R\sqrt{\eta Q/(bl)}).
\]

\Needspace{4\baselineskip}
\subsection{Combining the estimates}
Applying \eqref{newint} and \eqref{taperprincipal}, the normalized
principal part for $m$ is at most $P_m/(mW(b)H_*)$, by exact
balancing of the 48 bands. By \eqref{newchar} the absolute error
before normalization is at most
\[
 \nu_m(J) C_m\sqrt{X s_m n_0}\,\frac{z^2}{H_1^2}
       \left((1-\Delta_m)U^2+\frac{\rho_R V}{z}\sqrt{\frac{\eta Q}b}\right).
\]
Here the sum over $q$ precedes absolute values, just as in
\eqref{save}. Divide by $\mathcal H$, use $H_1^2\ge H_*H_2$
and bound the terms in $z^2$ and $z$ separately by
$z\le\e^{L/4-h_m}m^{-1/4}$. Since $Q/\sqrt N\le1/(ka)$, this gives
\begin{align}
 \mathcal E&\le
  \sum_{\substack{1\le m\le Y\\(m,N)=1}}
          \frac{E_m}{mW(b)H_*},\label{refinedbound}\\
 E_m&= P_m+
 \frac{2\nu_m(J) C_m\e^{-2h_m}\sqrt{s_m}}{\sqrt\delta\,H_2}
 \left((1-\Delta_m)U^2+
    \rho_R V\e^{h_m}m^{1/4}\sqrt{\frac{\eta}{bka}}\right).\nonumber
\end{align}
All denominators and both norms in this formula depend on $m$.

\Needspace{6\baselineskip}
\section{Uniform estimates for \texorpdfstring{$68\le L\le79$}{68 to 79}}\label{newverify}\label{sec:15}
In this section $C(K)$ always uses the primes through 300 in
place of $Y$. The script \texttt{check-refined.py} uses the two
integer programs \texttt{grid-density.cpp} and
\texttt{taper-table.cpp}. We specify the enclosures and the finite
case split in detail.

\Needspace{4\baselineskip}
\subsection{Bounds for the tapered weights}
Let $t$ be the length of the initial run of primes
$11,13,\ldots,61$ known to divide $bN$ from the current choices.
On $11\le\log z\le14$ we use
\begin{equation}\label{taperH}
 H_*\ge\frac{C(K)}{W(K)}
       \left(\log z+B_*+\sum_{p\mid K}\beta_p\right),
 \qquad B_*=
 \begin{cases}
 1.945 & t<3,\\
 1.974 & 3\le t<6,\\
 1.985 & t\ge6 .
 \end{cases}
\end{equation}
To see this, repeat Section~\ref{sec:9} with $H_K(x)$ replaced by
$\sum_{j\le x,\,(j,K)=1}\mu^2(j)h_0(j)(1-j^2/x^2)$.
The function is nondecreasing and obeys the same prime deletion
identity. Consequently \eqref{recurH} holds with center
$2.046+\sum_{p\mid K}\beta_p$ for primes through 251.
Use the same normalization $s_0$. Process the primes from 11
through 251, forcing those through $7,17,29$ respectively in the
three runs. For a forced prime the update is
$[l+(l-u')/(p-2),u+(u-l')/(p-2)]$, since only inclusion is allowed.
For the errors at negative arguments the lower bound for the
center includes all forced primes processed and the prime being
included, each once. The upper bound includes all primes processed
above 7. Primes above 251 may be dropped by the monotonicity of
$D_K$ in Section~\ref{sec:9}.

Use cells of length $1/400$ on $[0,14]$. At $v=i/400$ put
$n=\lfloor\e^v\rfloor$ and $D_0=10^{14}$. For squarefree
$j\le n$ coprime to 210 the program forms $r_j=\lfloor D_0 h_0(j)\rfloor$
and reports
\[
        r=\sum_j r_j,\qquad t'=\left\lfloor\sum_j r_j j^2/n^2\right\rfloor .
\]
With $u=n^2\e^{-2v}$ the initial unnormalized tapered sum lies
between $(r-(t'+1)u)/D_0$ and $(r+n-t'u)/D_0$. The cell update
uses opposite endpoints for the linear term as in Section~\ref{sec:9}.
The three minimum lower bounds, with $2.046$ added back, exceed
$1.94680$, $1.97552$ and $1.98612$ respectively.
This yields \eqref{taperH}.

For $U,V$ enlarge $\mathcal D$ by retaining only the coprimality
conditions at 210 and the known primes in $bN$ through 29 above 7.
If $t>6$ use the entire initial run instead. This gives 64 subsets
and 8 longer runs. All terms in the two expansions are nonnegative.
For each set the program starts at $z_0=22026$ and takes
$z_1=\min(\lfloor\e^{14}\rfloor+1,\lceil1.01z_0\rceil)$,
iterating to the last endpoint. Both $zU$ and $zV$ are
nondecreasing, so divide their upper bounds at $z_1$ by $z_0$.
For example the pair of bounds for 210 alone is $(.1196,.1492)$,
and the pair for all primes through 29 is $(.0806,.0551)$.

The arithmetic for $a(j),b(s)$ is as in Section~\ref{sec:9} with scale
$S_0=10^7$ and the same square root enclosures. Round $a(j)f_j$
and $jh_0(j)f_j$ up to multiples of $1/S_0$ at the grid endpoint.
The normalized local rounding errors in the bounds for $a(j)\sqrt j$
and $b(s)/\sqrt s$ are below $.001$ per step, since the indices are
below $1\,203\,000$ and have at most five prime factors above 7.
Thus the bounds $5S_0/\sqrt j$ and $2S_0\sqrt s$ for the scaled
coefficients still hold, including taper rounding. The estimate
$600 z S_0^3$ from Section~\ref{sec:9} fits in 128 bits even after multiplying
by $10^4$ for the final upward rounding. The sum of $r_j$ fits in
64 bits by $h_0(j)\le 3/j$ here, and $\sum r_j j^2$ fits in 128 bits.

\Needspace{4\baselineskip}
\subsection{Handling all factorizations of \texorpdfstring{$N$}{N}}
Fix divisibility by the initial odd primes through $p_0$, where
$7\le p_0\le61$, so that $b$ and $\tau$ are decided.
Let $\mathcal S$ consist of those dividing $N$ and
$\mathcal T$ of all primes $p_0<p\le300$. Use $R$ equal to 105
times the known factors of $bN$ among 11 and 13, extended to include
17 if $t\ge3$ and 19 if $t\ge4$.
Write $B_N=c-\sum_{p\in\mathcal S}\log p$.

For a lower bound on $H_2$, start with the distinct primes of
$bm\prod_{p\in\mathcal S}p$. Adjoin the smallest remaining primes
above $p_0$ until the next addition would take the sum of the
logarithms of the added primes above $B_N$. Denote the product
of the resulting set by $K'$. The algorithm stops below 300.
For each contributing $m$ this allows at least as many new primes
as actually occur in $K$, since $(m,N)=1$. The replacement
argument of Section~\ref{sec:9} still applies because $1-j^2/z^2$ decreases
with $j$. We therefore use in \eqref{refinedbound}
\[
 H_2\ge \frac{C(K')}{W(K')}
          \left(Z_m(a)+B_*+\sum_{p\mid K'}\beta_p\right)-2U^+ ,
\]
where $U^+$ is the tabulated upper bound. This quantity is checked
to be positive. Write $E_m^+$ for the bound on $E_m$ obtained
this way with both tabulated upper bounds.

Use the argument of Section~\ref{sec:6} with the following substitutions.
Put $A=\min(14,a/4-h)$ and take
\begin{align*}
 R_0&=A+B_*+\sum_{p\in\mathcal S}\beta_p+\sum_{p\mid b}\beta_p,
 &R_1&=R_0+\sum_{p\in\mathcal T}\beta_p,\\
 d_m&=Z_m(a)-A+\sum_{p\mid m,\,p\nmid b}\beta_p,
 &R_x&=R_0+\sum_{p\in\mathcal T}\beta_p x_p .
\end{align*}
For $m$ free of the primes in $\mathcal S$ define
\begin{align*}
 G_m&=\frac1m\prod_{p\in\mathcal S}\frac p{p-1}
     \prod_{\substack{7<p\le300\\p\notin\mathcal S,\,p\nmid b}}
                 \left(1-\frac1{(p-1)^2}\right)
     \prod_{\substack{p\mid m\\p>7,\,p\nmid b}}\frac{p-1}{p-2},\\
 F_m&=G_m\frac{E_m^+}{R_0}
                 \max_{i=0,1}\frac{R_i}{R_i+d_m}.
\end{align*}
These factors follow from \eqref{taperH} prime by prime. Primes
already dividing $b$ cancel in $W(K)/W(b)$, including when they
divide $m$. Use \eqref{dual} with budget $B_N$,
$\lambda_0=1/(300\log300)$, and the same definitions of
$\alpha,b_\ell,T,T_\ell$ as there. In particular each $T_\ell$
counts only terms having exactly one distinct prime factor in
$\mathcal T$. Try $iT/100$ for $i=70,72,\ldots,100$ as tangent
parameters. The sum of \eqref{newlower} and the resulting upper
bound for $\mathcal E$ must be strictly below one.

Begin with all eight assignments for $3,5,7$. If all primes in
the current segment divide $N$ and $p_0<61$, split on the next
prime to determine $b$. Otherwise evaluate the bound. When it
is at least $.9999$ and $p_0<61$, split again and use the two
new cases instead. This partitions all possibilities and stops
no later than 61. The maximum over the terminal cases in the
32 intervals, rounded upwards, is
\[
             \boxed{0.999898017}
       \qquad(68.0625\le L\le68.125).
\]
Both the 100-bit and 160-bit computations give this bound.
Thus the candidates have strictly greater weight than the failures.
Together with Sections~\ref{sec:1}--\ref{sec:11} this proves the assertion for $L\ge68$.
\Needspace{6\baselineskip}
\section{A smooth weight for \texorpdfstring{$63\le L\le68$}{63 to 68}}\label{smooth}\label{sec:16}

The earlier candidate weight vanishes at $p=N$, but remains large
as $p$ tends to zero. In the variable $t=r/X_q=1-p/N$ the latter
endpoint produces an expensive tail in the Mellin estimate. We now
use the same polynomial, vanishing at both endpoints, for both
counts. We also retain the dependence of the zero estimate on the
sieve modulus $[d,e]$. These refinements lower the cutoff from $\e^{68}$ to $\e^{63}$.

In Sections~\ref{sec:16}--\ref{sec:19} let $[a,c]\subset[63,68]$ be a cell specified
below. Keep the definitions of Sections~\ref{sec:12}--\ref{sec:15} with the following
parameters.
\begin{gather*}
 k=4,\quad h=13/4,\quad n=193,\quad r_+=1.003,\quad r_-=1.00299997,\\
 J=r_+^n<1.783,\quad\eta=J-1,\quad D=kr_+c.
\end{gather*}
Here $n$ replaces 48 as the number of bands. Keep the rule for $B$
in Section~\ref{sec:12}. Take $b$ to be the least $2^uB\ge448$, requiring
also $2^u\ge32$ if $B$ is a prime greater than 32.
Then $448\le b<2048$. If $B\mid105$, its power of two is at least
8. Otherwise $2^{u+1}\ge B$, so in every case $b$ is practical.
Take $\tau=1.025$ when some odd prime through 23 is missing from
$N$, and $\tau=1$ otherwise. The test $\sigma(b)\ge 2.05 b$ in
the former case is included in the program.

Start the grid at $40000000$, take successive floors of
$r_+x_i$, and stop at the first endpoint at least $11500000000$.
There are 1890 cells and $r_-<x_{i+1}/x_i\le r_+$.
Choose $Q=bx_i$ as in Section~\ref{sec:12}. To form $t'=q/b$ use the same
products of a power of two and strictly increasing primes above
61 as there. At a partial product $u'$ of $t'$ restrict the
next prime to be at most $A_bu'$, where $A_b$ is the largest of
$896,1088,1408,2368$ at most $2b$. This suffices for practicality.
The program \texttt{grid-mass.cpp} uses Section~\ref{sec:12}'s counting
algorithm with $A_b$ replacing 2048. The integer checks on the
square root limits still apply. Define $\delta$ as in Section~\ref{sec:12}
using $n$ bands and imposing also $\delta\le.000195n/b$ by
taking the smaller bound. Balance $\xi_q$ as before, so
$\sum_{q\text{ in band }j}\xi_q Q/q=n_0/n$ with $n_0=\delta Q$.
All the new bounds apply with $\sqrt N/D\le Q\le\sqrt N/(ka)$.
In particular $q^3>N$ and $D<273$.
There are at most five primes above 61 in $q$ by their product.
In \eqref{taperprincipal} we may therefore use $1.000941$,
by multiplying $1+1/(p(p-2))$ for $p=67,71,73,79,83$.

Put $f(t)=t(1-t^{10})\one_{0<t\le1}$ and $I=\int f=5/12$.
The candidate weight is now $f(1-p/N)\log p/(2I)$, still
multiplied by $\xi_qW(b)/W(q)$. This leaves the unit
$\mathcal H=NW(b)n_0/(2Q)$ unchanged.

\Needspace{4\baselineskip}
\subsection{Two certificates for Mellin transforms}
Write $P_u(v)=u/(u^2+v^2)$ and
$M(v)=\sum_i c_iP_{u_i}(v)$. We use two such functions, one
for each of the kernels
\begin{align*}
 F_p(x)&=f(1-x)/I,\\
 F_r(t;w,L)&=\frac{f(t)}{I}
 \left(1+\frac{10}w(t^{-1/10}-1)\right)
 \left(1-\frac1L\sum_{j=1}^{20}\frac{t^j}j\right),
 \qquad 25\le w\le40,\quad50\le L\le68.
\end{align*}
Writing the hat for the Mellin transform here, we need
\[
 |\widehat F(1/2+iv)|\le M(v),\qquad
 \sum_i c_i\e^{-u_i|x|}\ge0,
 \qquad \widehat F(s)=\int_0^\infty F(t)t^{s-1}\dd t .
\]
For the two lists define
\[
 C=\tfrac12\sum_i c_i,\qquad
 P=\sum_i\frac{2c_i u_i}{u_i^2-1/4},
 \qquad G=\frac12\sum_i c_i
 \begin{cases}
 \psi(1/2+u_i)-\log(2\pi)&(p),\\
 \psi(3/4+u_i/2)-\log\pi&(r).
 \end{cases}
\]
Here $\psi$ denotes the digamma function. The certified
inequalities are
\[
\begin{array}{c|rrr}
 & C\text{ upper bound}&G\text{ upper bound}&P\text{ in}\\ \hline
 p&1.1912&-2.041&(0,5)\\
 r&2.244&-.654&(0,3.02)
\end{array}
\]
For reproducibility the following lists give $20u_i$ and $10^6c_i$
in corresponding order, with line breaks within the longer lists.
\begingroup\small
\begin{align*}
 U_p={}&(12,15,20,30,40,60,80,120,180,280,420),\\
 V_p={}&(206910,-1050960,2906220,-9238980,26166470,-37846910,\\
       &\quad28250800,-8855810,2139020,-327230,32850),\\
 U_r={}&(12,14,16,20,26,32,40,50,64,80,100,120,160,200,260,340,440,600),\\
 V_r={}&(67,0,-157,-3467,103452,835136,346492,482113,257537,506784,\\
       &\quad 0,669759,215609,969655,137919,-14402,-12384,-6704).
\end{align*}
\endgroup
Summing the integer coefficients gives the exact values
$C=1.19119$ for $M_p$ and $C=2.2437045$ for $M_r$.
In particular the lower bound $C>2.242$ for $M_r$ is available
when estimating a term with a negative sign.

The program \texttt{spectral.py} verifies the rational
inequalities by integer polynomials. To check the first one,
expand $F$ on $(0,1)$ in powers $t^{j/20}$. Replace each such
power by $20/(j+10+20iv)$. In $X=(20v)^2$ clear positive
denominators in $M$ and in $M^2-|\widehat F|^2$. Check the
resulting polynomials on the nonnegative axis. For the second
inequality substitute $\exp(-|x|/20)=1/(1+X)$ and again clear
denominators. Positivity on this axis follows from nonnegative
coefficients after finitely many subdivisions. Each subdivision
substitutes $X=1+2z$ and $X=z/(z+2)$, $0\le z<\infty$, clearing
denominators. These two tests together cover the axis by continuity.
It is enough to check the four corners for $F_r$, by bilinear
interpolation in $1/w,1/L$ and the triangle inequality.
The bounds involving digamma are checked by ball arithmetic.

\Needspace{4\baselineskip}
\subsection{Lower bound for the total candidate weight}
Use the explicit formula of Section~\ref{sec:8} with $M$ in place of
one Poisson kernel and the constant polynomial 1. For this
application of that formula, and for $M_r$ below, use vertical
edges $1.05,-.05$, since $\min u_i=.6$. The prime series
converges absolutely and has nonpositive contribution after the
character average by the second certificate. Since $q>2$, exactly half the characters have each parity.
Averaging the two digamma values gives
$\tfrac12(\psi(1/4+u/2)+\psi(3/4+u/2))
=\psi(1/2+u)-\log 2$ by duplication, giving $G_p$. The mean log conductor is
$\log q-\sum_{p\mid q}(\log p)/(p-1)$, as follows by counting
characters on each prime power $p^e\Vert q$ of conductor dividing
$p^i$ for $0\le i<e$ and summing
$\sum_{i<e}\ph(p^i)/\ph(p^e)=1/(p-1)$. Thus the average absolute
zero cost for $F_p$, divided by $\sqrt N$, is at most
\[
 1.1912\left(\log q-\sum_{p\mid q}\frac{\log p}{p-1}\right)
           -2.041+\frac5{\ph(q)} .
\]

The secondary costs can be bounded directly. The polynomial
$F_p$ has no constant term. Its Mellin transform is regular at zero
and on $\Re s=-1/2$ has modulus at most $10^6/(1+|\Im s|^2)$.
Indeed the coefficients sum to zero, their absolute sum is below
5000 and $1\le j\le11$ for the powers $x^j$. Subtract
$1/(s+1)$ from each $1/(s+j)$. The argument of Lemma~\ref{mellin}
now bounds the integral by $10^8(1+\log q)/\sqrt N$ and the
residue by 5000. There are at most nine distinct prime factors of
$q$. In the unit $N/\ph(q)$ for $F_p$ the remaining losses,
including the principal pole allowance above, are bounded by
\[
 \frac5{\sqrt N}+\frac{\ph(q)}{N}
 \left(\frac{10^8(1+\log q)}{\sqrt N}+5000+
 \frac{L}{I}\left[2^{10}(D+1)+N^{1/3}+N^{.3}+20\right]\right)
 <.00006 .
\]
Here Section~\ref{sec:12}'s square-root count applies. The term 20 allows
both omitted Euler factors and ramified prime powers.
For $p\mid N$ the sum of $\log p$ is at most $L$.
The numerical test follows from $2\ph(q)\le J\sqrt N/(ka)$,
$D<273$, and $63\le L\le68$.

Put $F=W(b)/2$ and
\[
 \bar r=\frac1n\sum_{i=1}^n r_+^i,\qquad
 v_0=\frac1{n\bar r}\sum_{i=1}^n r_+^i i\log r_+.
\]
Using $\log q\le L/2-\log(ka)+i\log r_+$ in band $i-1$,
the normalized candidate lower bound is $1-\epsilon$ with
\begin{equation}\label{smoothlower}
 \epsilon=\frac{\bar r}{kF}
 \left[.5956\left(\frac12-
 \frac{\log(ka)-v_0+\log 2+\sum_{p\mid b}\beta_p}{c}\right)
                  -\frac{1.0205}c\right]+.00006 .
\end{equation}
This uses $\beta_p$ as in Section~\ref{sec:12}, hence it drops the positive
conductor savings for $3,5,7$.

\Needspace{6\baselineskip}
\section{A smooth majorant and the contribution from zeros}\label{smoothchar}\label{sec:17}
Retain the notation $Y,X,X_q,w_m,w_q,y_q,y_0,y_j^-,y^+,I_m,s_m$
of Section~\ref{sec:13} with the new parameters, so $s_m=|I_m|/n$.
Take only the moduli with $y_q<1$. Define
\[
 H(t)=\sum_{i=1}^{20}t^i/i,\qquad
 V_{d,b'}(t)=t^d(1-t^{b'})\one_{0<t\le1}.
\]
For $d=1$ and $d=.9$ in proportions $1-10/w_m,10/w_m$ let $U_y(t)$
be the corresponding mixture of
\[
 y^d\big[V_{d,10}(t/y)+(1-y^{10})V_{d+10,30}(t/y)\big].
\]
In this section take
\[
  g_q(t)=\tfrac12\left(F_r(t;w_m,L)-
                    (1-H(y_q)/L)U_{y_q}(t)/I\right).
\]
For $0<t\le y$ the expression being mixed equals
$t^d(1-t^{10}-(1-y^{10})(t/y)^{40})$. This is at most $t^d(1-t^{10})$. Since $H(t)\le H(y)$ there,
the subtraction preserves nonnegativity. For $y<t\le1$ use
$H(t)\le H(1)<3.6<L$, and both kernels vanish for $t>1$.
For a failure, $t=r/X_q>y_q$ and
\[
 \frac{f(1-p/N)}{2I}\log p
 \le\frac L{w_q}\Lambda(r)g_q(t).
\]
Indeed $w_q\ge w_m>30$ and $x=-\log t<11$ since
$y_q\ge2/D^2$. For $0\le x\le11$ and $w\ge30$ we have
\[
 (1-x/w)\big(1+10(\e^{x/10}-1)/w\big)\ge1 .
\]
After subtracting 1 and multiplying by $w$, the derivative is
$\e^{x/10}(1-(10+x)/w)-(1-10/w)$, which is nonnegative. Indeed, the first term
increases up to $x=w-20$ and then decreases, so it suffices
to compare its endpoint values on $[0,11]$. We have $\e^{1.1}(w-21)>w-10$.
Now use $\log r=w_q-x$ and $\log(1-t)\le-H(t)$.

Put $y'_j=y_0r_+^{2j+2}$, and let $b_j=3.6$ if $y'_j\ge.78$,
$b_j=y'_j/(1-y'_j)$ otherwise. Thus $H(y_q)\le b_j$. Use
$\nu_m$ from Section~\ref{sec:13} and set
\begin{equation}\label{smoothmain}
 P_m=\frac1n\sum_{j\in I_m}\nu_m(r_+^{j+1})
 \left[1.000941+\frac{.616}{w_m}-\frac{1.1598}c
 -(1-b_j/a)(y_j^-)^2\left(1+\frac{1-(y_j^-)^{10}}7\right)\right].
\end{equation}
For a retained $q$ in band $j$ the bracket bounds
$1.000941\cdot2\int g_q$. Indeed
$\int F_r\le1+(1390/2261)/w_m-1.1598/L$ by integrating
the monomials, dropping the negative mixed term.
For the cutoff use the smaller integral with $d=1$, since
$t^{.9}\ge t$ on $[0,1]$. The integral of $U_y/I$ is at least
$y^2(1+(1-y^{10})/7)$, since $\int V_{11,30}=5/84=I/7$.
Its derivative is $4y(4-3y^{10})/7\ge0$. In the positive
integral estimate use $1.000941\cdot1390/2261<.616$.

\Needspace{4\baselineskip}
\subsection{Zero terms at a given sieve modulus}
We shall choose $10<\log z\le13$ below. Use $\alpha_q$ and
$S_m(l)$ as in Section~\ref{sec:13}, and $\rho=\rho_R$ as in Section~\ref{sec:14}.
For $l=[d,e]$ put
\[
 T_l=\eta Q/(bl),\qquad
 D_l=\max\{1,(.84+\rho\sqrt{T_l})^2\},\qquad
 \mathcal B_l=s_m n_0D_l .
\]
The spacing proof gives $S_m(l)\le\mathcal B_l$. We claim
\begin{align}
 \left\langle\left|\sum_q\alpha_q\chi(q)E_\chi(X_q,g_q)\right|
                      \right\rangle
 &\le\sqrt{X\mathcal B_l}
         \left[C_m\max(10,\log l)+D_m\right],\label{specerr}\\
 C_m&=1.122+1.93(y^+)^{1.4},\nonumber\\
 D_m&=.074+2.6(y^+)^{1.4}+.10 .\nonumber
\end{align}
As in Section~\ref{sec:13} the main polynomial on the zeros has coefficients
$\alpha_q\sqrt{Q/q}$ and phases of frequency $\pm\log(q/Q)$.
For a cutoff at $y_q X_q$ the sign reverses, and a further
factor $y_q^{d+1/2}\le(y^+)^{1.4}$ and coefficients of modulus at
most one occur. These coefficients are nonnegative. In treating
each cutoff divide out $(y^+)^{1.4}$, leaving coefficients
$0\le a_q\le\alpha_q\sqrt{Q/q}$.

For either polynomial, apply the explicit formula to a Poisson
majorant $M$ first alone and then multiplied by the polynomial's
absolute square, continued as in Section~\ref{sec:8}. By orthogonality
the mean square is at most $\mathcal B_l$ on the real axis.
The term from primes is nonpositive by the same argument as in
Section~\ref{sec:8}, since the Fourier transform of $M$ is nonnegative
and all the shifted Fourier factors have nonnegative multipliers
after the character average. For the archimedean term put
$B_l=\max(3,\log l)$. The multiplier
$B_l-\log\pi+\Re\psi(3/4+iv/2)$ is positive, so the two resulting
integrals are at most $C B_l+G$ and $\mathcal B_l(C B_l+G)$,
respectively, with the $r$ convention for $G$. Here it matters
that $M$ and its Fourier transform are nonnegative as whole
functions, since some individual coefficients $c_i$ are negative.
The Poisson averages are evaluated by linearity only after
bounding the mean square.

The pole allowances, after dividing the second estimate by
$\mathcal B_l$, are at most $P/\ph(l)$ and
$P\cosh(\tfrac12\log J)\theta_l$, respectively, with
\[
 \theta_l=\frac{(\sum_{(q,l)=1}a_q)^2}{\ph(l)\mathcal B_l}
 \le\frac{J s_m n_0}{\ph(l) D_l}
 \le\frac{J\delta b W(l)}{\eta\rho^2}<.4 .
\]
Here $\sum a_q\le\sqrt J\,s_m n_0$. Pairing the two orders of
$q,q'$ gives the hyperbolic cosine, at most $1.043$.
Every prime of $l$ exceeds 7 and $l\le\e^{26}$, so $W(l)<1.54$
by the initial product through 37. Also $\rho>.5848$.
For $l>1$ we have $1/\ph(l)\le.1$.

Cauchy's inequality on the zeros, followed by the arithmetic
mean bound, thus gives for $F_r/2$ the coefficient of
$\sqrt{X\mathcal B_l}$ at most
\[
 \tfrac12\left(C B_l+G+
            \tfrac P2(.1+1.043\cdot.4)\right)
 \le1.122\max(10,\log l)+.074 .
\]
Here $C,G,P$ belong to $M_r$. For $l=1$ use 1 in place of
$.1$ on the left. Since then $B_l=3$, the same final bound
holds.

For $V_{d',b'}/(2I)$ apply the reciprocal square root integral
of Section~\ref{sec:8}. In place of its additive constant, for a single
Poisson kernel with parameter $u$ we now have
\[
 -\log\pi+\log(3/4+u/2)
        +\frac{2u}{u^2-1/4}(.1+1.043\cdot.4).
\]
This is at most $.88$ for $1.4\le u\le11.5$ and $2.01$ for
$11.4\le u\le41.5$, checked on subintervals of length $.05$.
Again $l=1$ is covered by replacing $B_l=3$ by 10.
The two factors $b'/(4I\operatorname{AGM}(d'+1/2,d'+b'+1/2))$
are bounded respectively by $1.172$ and $.758$, using six
iterations with the smallest allowed $d'$. The sum of the two
costs therefore contributes at most
$(y^+)^{1.4}(1.93\max(10,\log l)+2.6)$.

For all kernels the scale $T$ satisfies $\log T>25$,
since $y_qX_q\ge2ka\sqrt N/D^2$. For a $V$ kernel the
line integral in Lemma~\ref{mellin} costs at most
$10^5(1+26)\e^{-12.5}<10.1$, and the residue at zero at most 2.
The bound for the transform on that line follows directly from
$|b'/((s+d')(s+d'+b'))|\le1000/(1+|\Im s|^2)$ for the terms here.
Expand $F_r$ into the two $V_{d,10}$ kernels and their
20 monomial shifts. The sum of the absolute multipliers of
all kernels, including the two cutoff terms, is at most
$(3+3.6/63)/(2I)$. For deletion of powers at primes of $l$ use
$0\le g_q(t)\le t^{.9}\one_{t\le1}/(2I)$, so their cost is
at most $\log l/(2I(1-11^{-.9}))$. The total is below 82
per modulus. Finally
\[
 \frac{82\sum_q\alpha_q}{\sqrt{X\mathcal B_l}}
 \le82J\sqrt{\frac{\delta m}{(ka)^2}}<.10
\]
by the bound on $\delta$, $b\ge448$ and $m<205$.
This proves \eqref{specerr}.

\Needspace{6\baselineskip}
\section{Retaining the logarithm of the sieve modulus}\label{logsum}\label{sec:18}
Use $K=bNm$, the weights of Section~\ref{sec:14} and
\begin{align*}
 h_m&=\max\left\{\frac a4-13,\ \min\left(
 h+.61\max(0,\log(2/P_m))+.075\log m,\,
               \frac a4-\frac14\log m-10.01\right)\right\},\\
 Z_m(\ell)&=\min(13,\ell/4-h_m)-\tfrac14\log m,\qquad
 z=\exp Z_m(L),\\
 c_m&=2Z_m(c)+D_m/C_m,\qquad
 g_m=\e^{h_m}m^{1/4}\sqrt{\eta/(ka)},\qquad
 T_0=\rho g_m\sqrt{ka/(bD)} .
\end{align*}
Thus $10<\log z\le13$ and $c_m>20$. Here and in the
remaining ranges $C(K)$ uses the fixed cutoff 300 as in
Section~\ref{sec:15}, independently of $Y$.
The following calculation keeps the logarithmic saving when
$[d,e]$ is appreciably smaller than $z^2$.

For $0\le x\le1$ set
\[
 A(x)=1-\frac15\sum_{i=0}^8
        \frac{1}{2i+1}\left(\frac{1-x}{1+x}\right)^{2i+1}.
\]
Then $1\ge A(x)\ge A(0)>.58$, and
$A(x)\ge 1+\log(x)/10$ for $x>0$, by the series for
$\operatorname{arctanh}$. Also $0\le xA'(x)\le1/10$.
On expanding $|\lambda_d\lambda_e|$ take $d\mid j$, $e\mid j'$.
With $x=j/z,\ x'=j'/z$ one has
\[
 \max(10,\log[d,e])+D_m/C_m
 \le c_m-20+10(A(x)+A(x'))\le c_m .
\]
Indeed $[d,e]\le jj'$ and $2Z_m(c)-20+20A(0)>10$.

For a multiplier $B(x)$ write
\begin{align*}
 U[B]&=\frac1z\sum_{j\in\mathcal D} j h_0(j) f_j B(j/z),\\
 V[B]&=\frac1z\sum_s b(s)
 \left(\sum_{\substack{j\in\mathcal D\\s\mid j}}a(j)f_j B(j/z)\right)
 \left(\sum_{\substack{j\in\mathcal D\\s\mid j}}a(j)f_j\right).
\end{align*}
The diagonalization from Sections~\ref{sec:9} and~\ref{sec:14} applies by linearity
in each slot. Let $u,v,u_A,v_A,u_s$ be upper bounds for
$U[1], V[1], U[A], V[A], U[\sqrt{\cdot}]$, respectively.
All weights in these five sums are nonnegative. Put
\[
 W_U=(c_m-20)u^2+20u_Au,\qquad
 W_V=(c_m-20)v+20v_A.
\]
These bound the two sums arising from the constant and
$1/\sqrt l$ parts of the spacing estimate, with the logarithm
included. We can save a little more in the constant part.

In fact $\rho\sqrt{T_l}\ge T_0/\sqrt{xx'}$. Thus
\[
 \sqrt{D_l}\le 1+\rho\sqrt{T_l}
                         -\min(.16,T_0/\sqrt{xx'}).
\]
For $0\le d_0\le.16$, the last minimum is at least
$d_0-d_0^2\sqrt{xx'}/(4T_0)$ by completing a square. We may
therefore replace $W_U$ by $W_U-\Delta$, where
\[
 d_0=\min\left(.16,\frac{2T_0 W_U}{c_m u_s^2}\right),\quad
 \Delta=\max\left\{W_U\min(.16,T_0),\
       d_0W_U-\frac{c_m d_0^2 u_s^2}{4T_0}\right\}.
\]
In the second alternative we use $1-d_0$ times the bound $W_U$
and the crude $c_m$ in the positive correction.

Consequently, by the same normalization as in \eqref{refinedbound},
the failure weight divided by $\mathcal H$ is at most
\begin{align}
 \mathcal E&\le\sum_{\substack{m\le Y\\(m,N)=1}}
            \frac{P_m H_2+r_m}{m W(b)H_1^2},\label{logerr}\\
 r_m&=\frac{2\nu_m(J) C_m\e^{-2h_m}\sqrt{s_m}}{\sqrt\delta}
       \left(W_U-\Delta+\rho W_V g_m/\sqrt b\right).\nonumber
\end{align}
Here the principal term uses the first bound of
\eqref{taperprincipal} with the new local factor. The remainder
uses \eqref{specerr}, after summing over $q$, with $z^2$ and
$z$ bounded separately just as in Section~\ref{sec:14}.

We use both identities $H_1=H_*-U$ and $H_2=H_*-2U$.
If $H^-$ is a lower bound for $H_*$ with $H^->2u$, let
\[
 E_m^+=P_m+\frac{r_m}{H^--\min(2u,r_m/P_m)} .
\]
Then $(P_mH_2+r_m)/H_1^2\le E_m^+/H_*$.
For the denominator $H^--2u$ this follows at once from
$H_1^2\ge H_*H_2$. For the other choice, write $H=H_*$,
$r=r_m$, $P=P_m$ and use
\[
 r(H-U)^2-(rH-PU^2)(H-r/P)=H(r-PU)^2/P\ge0 .
\]
When $r/P\le2u$ we have $H\ge H^->2u\ge r/P$, so division
by $H-r/P$ is legitimate. Replacing $H$ in that denominator by
$H^-$ can only enlarge the bound.

\Needspace{6\baselineskip}
\section{Verification for \texorpdfstring{$63\le L\le68$}{63 to 68}}\label{logcert}\label{sec:19}

\Needspace{4\baselineskip}
\subsection{The five sums}
For $u,v,u_A,v_A,u_s$ the program \texttt{taper-log.cpp} uses
the 72 choices of forbidden primes of Section~\ref{sec:15}. It starts
at $z_0=20000$ and advances to $z_1=\lceil1.005z_0\rceil$,
truncating the last step at $\lfloor\e^{13}\rfloor+1$.
It uses the numerators at $z_1$ with denominator $z_0$.
For $U[1]$ and $V[1]$ this is valid by monotonicity of $f_j$.
For the other sums, evaluate the multiplier at
$\lceil4096j/z_1\rceil/4096$ and round up. Since
$z_1/z_0\le1.00505$ and $x A'(x)\le1/10$, the tables for $U[A]$
and $V[A]$ require additions $.00051u$ and $.00051v$.
For $U[\sqrt{\cdot}]$ multiply the table by $1.0026$.
The script uses all three corrections.

The program uses Section~\ref{sec:15}'s integer arithmetic with the same
scale $10^7$. For $A$ it rounds down the argument of the sum,
each product forming an odd power and each quotient, before
subtraction. For the square root it uses a checked integer square
root and adds one unit. To update the two factors of $V[A]$
with old sums $a,b$ and new terms $v,w$, it adds
$w(a+v)+vb$. The size bounds of Section~\ref{sec:15} still hold with room
to spare, since the largest index is now $442414$ and the
additional multipliers are bounded by $1+10^{-7}$ before the
last product rounding. In particular the largest square root
table input before division is at most $4096\cdot10^{14}<2^{59}$.

\Needspace{4\baselineskip}
\subsection{A denominator bound keeping track of the number of primes}
For $10<\log z\le13$ we use \eqref{taperH} with
\[
 B_*(Z)=\begin{cases}2.0105&10<Z<11,\\2.0248&11\le Z\le13,\end{cases}
 \qquad Z=Z_m(a).
\]
For both $K$ and the replacement $K'$ of Section~\ref{sec:15} there are
at most 20 distinct prime factors above 7. Indeed the log of
their product is at most $68+\log61+\log205<77.44$,
whereas the first 21 primes above 7 have log product above 78.
The bound for $K'$ uses the logarithmic budget in its construction.

Apply \eqref{recurH} as in Section~\ref{sec:15} with the same center
$2.046$, processing the primes from 11 through 251. We now keep
separate enclosures for each cardinality $0,\ldots,20$.
The mesh is $1/3200$ on $[0,13]$. The initial values of $D_{210}$
at the mesh endpoints are computed by the two integer sums
of Section~\ref{sec:15}. For each cardinality store lower and upper bounds
for the center $B_K=2.046+\sum_{p\mid K}\beta_p$ and, in each
cell, for the error $E_K$. Begin with just cardinality zero.
On processing $p$ keep all old enclosures and form the inclusion
case for each old cardinality $j<20$. Add $\beta_p$ to the
old center interval. With $[l,u]$ the old error interval
and $[l',u']$ the new one at the shifted argument, take
\[
          [l+(l-u')/(p-2),\ u+(u-l')/(p-2)].
\]
As in Section~\ref{sec:9} the shifted argument is covered by two earlier
cells, or by the exact rule for negative arguments using the
new center interval. At the crossing of zero include the new
first cell as well. Only after forming the entire inclusion
case do we take its interval hull with the old bounds for
cardinality $j+1$. Processing $j$ downwards implements this rule.

The script rounds these endpoints outwards in units of $10^{-8}$.
The mesh width is an integral multiple of this unit. The checked
input and intermediate errors have absolute value below 100,
so signed 64-bit sums and differences in these updates suffice.
The lower bounds for $2.046+E_K$, with denominator $10^8$,
have numerators $201057323$ on $[10,13]$ and $202485636$
on $[11,13]$. Omitting larger prime factors is justified by
monotonicity of $D_K$ as in Section~\ref{sec:9}.

\Needspace{4\baselineskip}
\subsection{The final case split}
For $H^-$ use the bound for $K'$ in Section~\ref{sec:15} before subtraction
of $2u$, with this $B_*(Z_m(a))$. Now use the majorants $E_m^+$
following \eqref{logerr}. Retain the dual calculation of Section~\ref{sec:15}
with $A=\min(13,a/4-h)$ and with $2.0248$ for the constant in
$R_0$. In $d_m$ include also $B_*(Z_m(a))-2.0248$.
For $R_1$ it is enough to add to $R_0$ the $\beta_p$ of the
smallest primes in $\mathcal T$ through the first prime for
which their cumulative log exceeds $B_N$. This bounds $R_x$
since $\beta_p$ is nonincreasing there. The dual parameters are
$iT/100$ for $i=88,90,\ldots,100$. The subdivision rule is
unchanged except for the new choices of $b$ and $\tau$.
Every terminal case bounds the sum of \eqref{smoothlower}
and \eqref{dual}.

The calculation in \texttt{check-log.py} covers
$[63,63.5]$, $[63.5,64]$, $[64,65]$, $[65,68]$ in cells of
length $1/16,1/8,1/4,1/2$, respectively. The maximum of the
terminal bounds in the 22 cells, rounded upwards, is
\[
 \boxed{0.999893926}\qquad(63.125\le L\le63.1875).
\]
Thus the total candidate weight exceeds the total failure
weight on this entire range. Together with Sections~\ref{sec:1}--\ref{sec:15}
this proves the assertion for $L\ge63$.

\Needspace{6\baselineskip}
\section{Grouping the small cofactors for \texorpdfstring{$60\le L\le63$}{60 to 63}}\label{group}\label{sec:20}

For a fixed $m$, Section~\ref{sec:17} used Cauchy's inequality on a
polynomial in $q$ and the constant polynomial $1$. There is a
second polynomial available. We take a common sieve level for
the small $m$ and carry their sum inside the character average.
The factor $\sum m^{-1/2}$ in an absolute bound can then be
replaced, for most sieve moduli, by $(\sum m^{-1})^{1/2}$.
Moreover, the prime sum in the explicit formula detects the
pairs $m,m'$ with $m'/m$ a prime power. We retain this saving.

\Needspace{4\baselineskip}
\subsection{Moduli and weights}

Keep Section~\ref{sec:16}'s rule for $b$, but set $\tau=41/40$ whenever
$\sigma(b)\ge2.05b$ and $\tau=1$ otherwise. Use
\[
 k=4,\quad n=212,\quad r_+=1.003,\quad r_-=1.002999,\quad
 J=r_+^n<1.89,\quad D=kr_+c,\quad \eta=J-1 .
\]
Take the largest $t_0\le2b$ from the list
\[
 \begin{gathered}
 128,256,512,640,768,896,1024,1152,1344,1664,\\
 2048,2368,2752,3200,3712 .
 \end{gathered}
\]
Use Section~\ref{sec:16}'s construction of $q=bt$ with $t_0$ as $A_b$,
starting at $x_0=10^6$ and ending at the first grid endpoint
at least $\lfloor 1.2\cdot10^{12}/t_0\rfloor$. The ratios are
at least $r_-$ and at most $r_+$. In Section~\ref{sec:12}'s formula for
$\delta$, use $n$ bands and cap the minimum by $.00042$ before
multiplying by $n/b$. The code verifies availability of the
bands and positivity of $\delta$ for every case used.
The inequality $t_0 x_{\rm last}< 2^{41}$ ensures the prime
table bounds, and no $t$ can have six prime factors above 61.
The coefficient $1.000941$ therefore still applies.
The lower bound $1-\epsilon$ in \eqref{smoothlower} is unchanged
apart from the band parameters. Indeed $q\ge\sqrt N/253$,
$q^3>N$, $q$ has at most nine prime factors and the secondary
bound of Section~\ref{sec:16} is still below $.00006$. Use
$L\le63$, $D<253$, $\ph(q)/\sqrt N\le1.89/480$ and
$N\ge\e^{60}$ after separating the negative powers of $N$.

Let $Y=\lfloor D/\sqrt{2\tau}\rfloor$ and put
\[
 M=\left\lfloor\frac D{J\sqrt{2\tau}}\right\rfloor\le100,
 \qquad h_g=25/8,\qquad z_g=\exp(L/4-h_g).
\]
For $m\le M$ every band is retained. Use $K=bN$ and the
same Section~\ref{sec:14} weights at $z_g$ for the entire group, including
all $m$ coprime to $N$. In particular a prime dividing $m$ may now
divide $l=[d,e]$. The congruence then has no solution since
$(l,N)=1$, and the corresponding term vanishes by $\chi(m)=0$. Write $w_0=w_M$, $X=N/Q$.
Set $y=y_q$ as in Section~\ref{sec:17}, $y_m^+=2\tau m^2 J^2/D^2$, and use
\begin{equation}\label{gf}
 g_{qm}(v)=\frac12\left[F_r(v;w_0,L)
 -\frac{1-3.6/a}{I}\sum_{d}\pi_d y^d V_{d,10}(v/y)\right],
 \quad \pi_{.9}=\frac{10}{w_0},\quad \pi_1=1-\pi_{.9}.
\end{equation}
For $0<v\le y\le1$, $1-(v/y)^{10}\le1-v^{10}$ and
$\sum_{i\le20}v^i/i\le3.6$, proving nonnegativity.
On failures the cutoff vanishes. The comparison of Section~\ref{sec:17}
holds since $w_q\ge w_0>29$ and $-\log v<11$. Its derivative
test still works, using $\e^{1.1}(w-21)>w-10$ for $w\ge29$.
The same derivative estimate applies to the individual tail,
since for $M<m\le Y$ we have
$w_m\ge30+\log(240/(1.89\cdot179))>29$.
All the $w$ parameters in the Mellin certificates are in $[25,40]$.

For $m\le M$ replace \eqref{smoothmain} by
\[
 P_m=\frac1n\sum_{j=0}^{n-1}\nu_m(r_+^{j+1})
 \left[1.000941+\frac{.616}{w_0}-\frac{1.1598}c
 -(1-3.6/a)(y_j^-)^2\right].
\]
This uses $\int y^d V_{d,10}(v/y)\dd v\ge I y^2$.
Write $x_m=m^{-1}\prod_{p\mid m,\,p\nmid bN}(p-1)/(p-2)$.
In the principal coefficient apply \eqref{taperprincipal} with
$qm$ in place of $q$. The primes of $m$ outside $bN$ cost
at most the extra product in $m x_m$, whether or not they
also divide $q$. Thus, in our unit $\mathcal H$, the group
has principal contribution at most
\begin{equation}\label{pg}
 \frac{P_g H_2}{W(b)H_1^2},\qquad
 P_g=\sum_{\substack{m\le M\\(m,N)=1}}x_mP_m .
\end{equation}

\Needspace{4\baselineskip}
\subsection{Two polynomials on the zeros}

Let $\mathcal S$ be the set of known divisors of $N$ as in
Section~\ref{sec:15}, consisting only of primes. Write
\[
 w=\log\frac N{JQM},\qquad w_*=c/2+\log(D/(JM)),\qquad
 w_0\le w\le w_* .
\]
On $s\ge0$ use the probability measure $\dd\mu=w\e^{-ws}\dd s$.
We separate the logarithm in the upper weight by the identity
\[
 \frac L{\log(N/(qm))}
    =\frac Lw\int_0^\infty
           \left(\frac q{JQ}\right)^s\left(\frac mM\right)^s\dd\mu,
 \qquad \frac Lw\le\nu_M(J).
\]
In the following five sums $1\le m\le M$ and $m$ is free of
the primes in $\mathcal S$. Set $x'_m=(y_m^+)^{1.4}$ and
\begin{align*}
 A_1&=\sum_m\frac1{m(1+2\log(M/m)/w_*)},
 &A_2&=\sum_m\frac{\log m}{m(1+\log(M^2/m)/w_0)},\\
 A_3&=\sum_m\frac{(x'_m)^2}{m(1+2\log(M/m)/w_*)},
 &A_4&=\sum_m\frac1m,\qquad A_5=\sum_m\frac{(x'_m)^2}{m}.
\end{align*}
Let $l=[d,e]$, $D_l$ as in Section~\ref{sec:17}, $\mathcal B=n_0D_l$ and
$B_l^+=\max(13,\log l)$. The following bounds refer to the
zero terms alone, before multiplying by $\lambda_d\lambda_e$ and
normalizing. For $l>M$ we claim the bound
\begin{equation}\label{twozero}
 \nu_M(J)\sqrt{X\mathcal B}\,(C_g B_l^+ +D_g),
\quad
 \begin{aligned}
 C_g&=1.122\sqrt{A_1}+1.172\sqrt{A_3},\\
 D_g&=(.34-1.121 A_2/A_1)\sqrt{A_1}+1.35\sqrt{A_3}.
 \end{aligned}
\end{equation}
For $l\le M$ a separate bound is
\begin{equation}\label{smallzero}
 9\nu_M(J)\sqrt{X\mathcal B\lceil120/l\rceil}\,
                  (1.122\sqrt{A_4}+1.172\sqrt{A_5}).
\end{equation}

Indeed the congruence $qmr\equiv N\bmod l$ is reduced, since
$(l,N)=1$. It contributes the factor
$\overline{\chi(N)}\chi(q)\chi(m)$ in the character average.
After removing the common phase, the $\sqrt X$ and $L/w$,
the $F_r$ zero coefficient factors into
\begin{align*}
 U_\chi(v)&=\sum_q \xi_q\frac{W(b)}{W(q)}
       \sqrt{\frac Qq}\left(\frac q{JQ}\right)^s
             \chi(q)(q/Q)^{-iv},\\
 T_\chi(v)&=\sum_{\substack{m\le M\\(m,N)=1}}
       \frac{\chi(m)}{\sqrt m}\left(\frac mM\right)^s m^{-iv}.
\end{align*}
For a cutoff kernel the signs of the frequencies reverse,
since $y_q N/(qm)$ is proportional to $qm$. The extra factors
are $(q/(JQ))^{2d+1}$ and $(y_m^+)^{d+1/2}\le x'_m$.
Apply Cauchy on $s,\chi,\gamma$ jointly using the majorant
$M_r$ of Section~\ref{sec:16}, or the positive mixture of Poisson kernels
from Section~\ref{sec:8} for the cutoff. Divide each second moment by its
own bound for the polynomial norm, then use the arithmetic
mean bound for their geometric mean.

For clarity, write $(C,G,P)$ for the three integrals of the
Poisson majorant in Section~\ref{sec:16}, before the outer factor $1/2$.
The proof in Section~\ref{sec:8} gives an integral contribution at most
$CB+G$ times the squared norm if $B\ge\max(3,\log l)$.
All prime terms have favorable sign. For $U_\chi$ the squared
norm is bounded by $\mathcal B$, by Section~\ref{sec:14}. The pole cost
after this normalization is at most $P\theta_q$, where
\[
 \theta_q\le\frac{\bar r n_0}{\ph(l)D_l}
 \le\frac{1.54\bar r\delta b}{\eta\rho^2}<.65 .
\]
In fact the two factors evaluated at the pole are bounded by
$\sum\xi_q Q/q=n_0$ and $\sum\xi_q\le\bar r n_0$, in either
order. This also works for the individual tail $m>M$, with
$n_0$ replaced by $s_m n_0$ in both factors. The active bands
form an initial segment.

For $l>M$ the $m$'s are distinct modulo $l$. Orthogonality,
followed by integration over $s$, gives the squared norm bound
$A_1$ for the uncut kernel, and $A_3$ for the cutoff. Indeed
$\int(m/M)^{2s}\dd\mu=(1+2\log(M/m)/w)^{-1}$ and the
mean square contains only diagonal terms.
There is a further saving in the uncut estimate. In the explicit
formula for $|T_\chi|^2 M_r$ take the prime power $j$ and the
pair $m',m$ with $jm'=m$ for each eligible $m$ coprime to $l$.
All divisors $m'$ are eligible. The phase shift is zero at the
Fourier argument $\log(jm'/m)$, so the Fourier factor is
$\pi\sum_i c_i=2\pi C$. The character factor
$\chi^*(j)\chi(m')\overline{\chi(m)}$ is one since $(m,l)=1$.
The two coefficients and $j^{-1/2}$ give
$m^{-1}(m^2/(jM^2))^s\ge m^{-1}(m/M^2)^s$.
Using $\sum_{j\mid m}\Lambda(j)=\log m$ shows that the
integral and prime contributions together are bounded by
\[
 (CB+G) A_1-2C A_2,\qquad B=\max(11,\log l).
\]
Here the $A_1$ summands are upper bounds using $w_*$ and the
$A_2$ summands are lower bounds using $w_0$. In extending the
combined sum to all $m$ free of $\mathcal S$, each new summand
is nonnegative since $11+G/C>2\log120$ and
$\log(M^2/m)/w_0\ge2\log(M/m)/w_*$. Here the actual $G$
is greater than $-.655$ by the same ball evaluation as in
Section~\ref{sec:16}. The saving is used
only with the uncut kernel, whose frequencies have the indicated
negative sign.

For the $m$-polynomial, with cutoff or without, the pole product
before division by $\ph(l)$ is at most $M A_5$ or $M A_4$,
respectively. In the uncut case just drop $(m/M)^s$. For the
cutoff extend each factor to the same set as in $A_5$ and use
\[
 (\textstyle\sum x'_m)(\textstyle\sum x'_m/m)
          \le M\textstyle\sum (x'_m)^2/m ,
\]
by the rearrangement inequality, since $x'_m$ and $x'_m/m$
increase. For $l>M$ the normalized pole multiplier $\theta_m$
is therefore at most $1.54\cdot1.4 M/l$, since
$A_4\le1.4 A_1$ and $A_5\le1.4 A_3$.
In particular $\theta_m<.14$ for $l>2000$, and $\theta_m<2.16$
for $l>M$.

For the uncut kernel, the resulting bound divided by
$\nu_M(J)\sqrt{X\mathcal B A_1}$ is
\[
 \frac{CB+G}{2}+\frac{P(\theta_m+\theta_q)}4
                         -\frac{C A_2}{2 A_1}
 \le 1.122 B_l^+ +.34-1.121 A_2/A_1.
\]
For $M<l\le2000$ use $B=11$ and $B_l^+=13$, and otherwise
use $B\le B_l^+$. The constants are those of Section~\ref{sec:16},
including $C>2.242$.

For the cutoff, take $B=\max(3,\log l)$ and use Section~\ref{sec:17}'s
AGM computation. For $l>2000$ the additive constant for each
Poisson kernel at $1.4\le u\le11.5$ is at most
\[
 -\log\pi+\log(3/4+u/2)+
            \frac{2u}{u^2-1/4}(\theta_q+\theta_m)\le1.12.
\]
For $M<l\le2000$, increasing the multiplier sum from $.8$ to
$2.81$ raises this bound by at most $3.30$ and $B\le7.61$.
Thus the cutoff bound after division by
$\nu_M(J)\sqrt{X\mathcal B A_3}$ is at most
$1.172 B_l^++1.35$. This proves \eqref{twozero}.

For $l\le M$ take $B=\max(3,\log l)$ in both estimates and
drop the prime saving. There are at most $D'=\lceil120/l\rceil$
indices per class, so the two squared norm bounds for $m$
are $D'A_4,D'A_5$. Now $\theta_m\le1.54M/(l D')\le1.54$.
Since $B<4.79$, the uncut cost in units of $C/2$ is below 9.
The last displayed digamma bound with multiplier sum $2.2$
is at most $3.55$ on $[1.4,11.5]$, giving \eqref{smallzero}.
The numerical digamma majorants use separate endpoint bounds
on intervals of length $.05$ in the verifier.

\Needspace{4\baselineskip}
\subsection{Elementary costs and small sieve moduli}

All scales $T$ in the transforms satisfy $\log T>23$, since
$y_q X_q\ge 2ka\sqrt N/D^2$, and the uncut scales are
at least this large. We detail an elementary allowance of 36
per pair $(q,m)$ before applying its external weights, after
averaging over characters. Each $V_{d',b'}$ in \eqref{gf} or
Section~\ref{sec:17} has $d'\ge.9$, $b'=10$ or $30$ and on
$\Re s=-1/2$ its transform has absolute value at most
$188/(1+|\Im s|^2)$. Indeed each denominator factor is at
least $.4\sqrt{1+|\Im s|^2}$. The integral in Lemma~\ref{mellin}
is then below $188\cdot100/\sqrt T<.20$ by its displayed
logarithmic derivative bound and $\log l\le26$.
The residue at zero is at most 2. To include $F_r$, write
$t^{d'}(1-t^{10})$ and each of its monomial shifts as $V$ kernels.
The sum of the absolute coefficients, including both possible
cutoff terms, is at most $(3+3.6/58.75)/(2I)<3.68$. This
also covers Section~\ref{sec:21}.
In deleting powers of a prime $p\mid l$, at most the proportion
$1/(p-1)$ of the characters are induced by a character unramified
at $p$. Since the total weight is bounded by $v^{.9}/(2I)$ for
$0<v\le1$ and is zero outside the unit interval, deletion costs
at most
\[
 \sum_{p\mid l}\frac{\log p}{(p-1)2I(1-p^{-.9})}
 \le \frac{26}{10\cdot2I(1-11^{-.9})}<4.
\]
Thus $3.68(2+.20)+4<36$. The deletion estimate holds
after averaging because all additional character factors have
absolute value at most one.

For the small moduli we have $|\lambda_d|\le1$. Indeed in
$H_1$, for $j=dk$ with $(k,d)=1$, count all $ek$, $e\mid d$,
using $f_{ek}\ge f_{dk}$ and $\sum_{e\mid d}h_0(e)=\ph(d)h_0(d)$.
There are at most $3^{\omega(l)}$ ordered pairs with $[d,e]=l$,
where $\omega(l)$ counts distinct prime factors. The sums of
$9\cdot3^{\omega(l)}\sqrt{\lceil120/l\rceil}$ and of the same
terms divided by $\sqrt l$ over $l\le120$ coprime to 210
are below 1450 and 330. Apply \eqref{smallzero} with
$\sqrt{D_l}\le1+\rho\sqrt{\eta Q/(bl)}$.
Put $X_0=\exp(a/2)$, $Q_0=X_0/(ka)$, $F=W(b)/2$, and write
$H^-$ for the Section~\ref{sec:19} lower bound on $H_*$ for the grouped
weights and $u$ for the upper bound on $U$ there.
The normalized small-modulus and elementary allowances are
\begin{align*}
 E_s&=\frac{\nu_M(J)(1.122\sqrt{A_4}+1.172\sqrt{A_5})}
                  {F X_0\sqrt\delta}
       \left(1450+330\rho\sqrt{\eta Q_0/b}\right),\\
 E_a&=\frac{36\nu_M(J)\bar r M\e^{-2h_g}}{ka F}
              \left(\frac{u}{H^--u}\right)^2 .
\end{align*}
For the first estimate use $1/\sqrt N\le1/X_0$ and
$Q/N\le Q_0/X_0^2$, separately. For the second use
$\sum\xi_q\le\bar r n_0$, $\sum|\lambda_d|=z_g U/H_1$,
$z_g^2=\sqrt N\e^{-2h_g}$, and $H_1=H_*-U$.

\Needspace{4\baselineskip}
\subsection{Completing the sieve estimate}

For the group use the Section~\ref{sec:18} formula for $r_m$ at $m=1$
with $h_m=h_g$, $\nu_m(J)=\nu_M(J)$, $s_m=1$,
$C_m=C_g$, $D_m=D_g$, and the common $K=bN$.
Call the result $r_g$. Indeed
\[
 2(c/4-h_g)-4\sum_{i=0}^8\frac1{2i+1}>13 ,
\]
so the Section~\ref{sec:18} polynomial majorant works with $B_l^+$.
Although $D_g$ can be negative, the coefficient
$2(c/4-h_g)+D_g/C_g$ is checked to exceed 20.
All terms of the majorant for $l>M$ are therefore nonnegative
and we may include all $l$ in summing it. The contribution
of the group, apart from $E_s+E_a$, is bounded by
\[
 \frac{P_gH_2+r_g}{W(b)H_1^2}
 \le \frac{1}{W(b)H_*}
       \left(P_g+\frac{r_g}{H^--\min(2u,r_g/P_{\min})}\right),
 \qquad P_{\min}=\sum_{2^j\le M}\frac{P_{2^j}}{2^j}.
\]
Here $P_{\min}\le P_g$ because $N$ is odd. This is precisely
the last algebraic inequality of Section~\ref{sec:18} with a possibly
smaller denominator.

For $M<m\le Y$ retain the individual estimates of Sections~\ref{sec:17}--\ref{sec:19}.
Use $h=13/4$, and in $h_m$ replace $10.01$ by $8.01$.
The outer maximum with $a/4-13$ has no effect. Keep
$C_m=1.122+1.93(y^+)^{1.4}$ and use
$D_m=.55+3.1(y^+)^{1.4}$. To check the modifications in
\eqref{specerr}, the two pole multipliers sum to at most $.75$
for $l>1$ by the bound on $\theta_q$ and $1/\ph(l)\le.1$.
For the two cutoff kernels the additive constants are bounded
by $1.12$ and $2.22$, using the preceding $.05$ mesh also on
$[11.4,41.5]$. Thus $1.172\cdot1.12+.758\cdot2.22<3.1$.
The uncut additive constant before elementary errors is at most
$(-.654+3.02\cdot.75/2)/2<.24$. When $l=1$ the increase
of $1/\ph(l)$ to 1 is absorbed by using 10 in place of 3.
The elementary allowance divided by $\sqrt{X_m\mathcal B_l}$
with $X_m=N/(Qm)$ is bounded as in Section~\ref{sec:17} by
$36J\sqrt{\delta m}/(ka)<.10$.

For $Z=Z_m(a)<10$, omit the logarithmic decrement. In the
parentheses in the expression for $r_m$ use instead
\[
 c_m\left\{(1-\min(.16,T_0))u^2+
                  \rho v g_m/\sqrt b\right\},
\]
where $c_m,T_0,g_m$ are from Section~\ref{sec:18}. This follows directly
from $\max(10,\log l)\le 2Z_m(c)$ and the spacing estimate in
Section~\ref{sec:14}. Bound $u,v$ here by the larger of the old bounds
and those from the same integer computation starting at
$z_0=2900$ and ending at $22028$. These ranges overlap and
$2900<\e^8$. The smaller table only uses $U[1],V[1]$.
With the same mesh and arithmetic as in Section~\ref{sec:19}, the
lower numerators for the shift on $[8,13]$ and $[9,13]$ are
$191029291$ and $197306079$ in units of $10^{-8}$.
We use $B_*(Z)=1.9102$ on $[8,9)$ and $1.973$ on $[9,10)$.
For $Z\ge10$ keep the previous shift bounds.

\Needspace{4\baselineskip}
\subsection{Uniformity in the prime factors of \texorpdfstring{$N$}{N}}

Apply Section~\ref{sec:15}'s dual estimate with $A=a/4-h_g$ and
$B_*(A)=2.0248$. For clarity, write $G$ for $G_1$ of that
section, and put $x_m^0=m^{-1}\prod_{p\mid m,\,p>7,\,p\nmid b}
(p-1)/(p-2)$ for $m$ free of $\mathcal S$. On eligible $m$
it equals $x_m$. Compute the sum $T$ by the following rules.
\begin{enumerate}
\item For $m\le M$ use $(G/R_0)x_m^0 P_m$. There is no $d_m$
shift since the grouped denominator is independent of $m$.
\item For $m>M$ use Section~\ref{sec:19}'s individual $F_m$, with
$d_m=Z_m(a)-A+B_*(Z_m(a))-2.0248+
 \sum_{p\mid m,\,p\nmid b}\beta_p$.
\item Add the nonnegative term
$(G/R_0)r_g/(H^--\min(2u,r_g/P_{\min}))$ to $T$ only.
It is never included in a loss $T_\ell$.
\end{enumerate}
The group bounds used only the known set $\mathcal S$ to
enlarge the two moment estimates, so the last term applies
for every completion of that set. The upper bound on $R_x$
and the replacement product $K'$ for $H^-$ use the same
budget rules as before. Use the tangent parameters of Section~\ref{sec:19}.
Finally add $\epsilon+E_s+E_a$ outside the dual bound.

The program \texttt{grouped.py} splits a case when its bound
is at least $.9998$ and the fixed primes do not yet extend
through 61. As before, first decide $b$ whenever all the
primes fixed so far divide $N$. The logarithmic cells have
lengths $1/16,1/8,1/4,1/2$ over $[60,60.5]$, $[60.5,61]$,
$[61,62]$, $[62,63]$, respectively. There are 18 cells and
1009 terminal cases in total. The largest bound, rounded up,
is
\[
 \boxed{0.999780541}\qquad (61\le L\le61.25).
\]
The interval calculations at 100 and 160 bits both give this
upper bound. Thus the candidate weight exceeds the failure
weight. This proves Theorem~\ref{thm:analytic} for $L\ge60$.

\Needspace{6\baselineskip}
\section{Cofactor-dependent cutoffs for \texorpdfstring{$58.75\le L\le60$}{58.75 to 60}}\label{short}\label{sec:21}

We retain Section~\ref{sec:20}'s family of moduli and the grouping of
the small cofactors. Three estimates are sensitive to taking
a maximum too early. First, a large cofactor can increase the
divisor sum of the part that is already practical. Second,
the zero terms from a cutoff are concentrated towards the upper
end of the range of $q$. Third, most large sieve moduli admit
no collisions between distinct $q$ in a fixed class. We now
use all three observations and refine the numerical estimates
of the sieve sums.

Take $[a,c]\subset[58.75,60]$, $k=4$, $n=212$ and
$r_+,r_-,J,\eta,D,b,Q,\delta$ as in Section~\ref{sec:20}.
Set $h_g=3$, so that
\[
 z_g=\exp(L/4-3),\qquad 11.5<A=a/4-3\le\log z_g\le12.
\]
Use the same data and balancing rule for the bands. The verifier
checks the availability and positive mass of the required bands.
We have $D<241$, $q^3>N$ and $q/b\le1.89\e^{30}/(235\cdot448)$.
This last quantity is less than $67\cdot71\cdot73\cdot79\cdot83$,
so at most four primes above 61 occur in $q$.
Their product of local correction factors is at most
\[
 \prod_{p=67,71,73,79}\left(1+\frac1{p(p-2)}\right)<1.000792 .
\]
Use \eqref{smoothlower} with $.00008$ in place of $.00006$.
Indeed $\ph(q)/\sqrt N\le1.89/470$ and $\log q<30$.
With $a_0=58.75$, $X_*= \e^{a_0/2}$ the secondary bound
of Section~\ref{sec:16} is at most
\[
 \frac5{X_*}+\frac{1.89}{470}
 \left\{\frac{31\cdot10^8}{X_*^2}+\frac{5000}{X_*}
 +\frac{60}I\left(\frac{2^{10}\cdot242+20}{X_*}
       +\e^{-a_0/6}+\e^{-a_0/5}\right)\right\}<.00008.
\]

\Needspace{4\baselineskip}
\subsection{A separate cutoff for each cofactor}

Use
\[
 Y=\left\lfloor\frac{D}{\sqrt 2}\right\rfloor\le171,\qquad
 M=\left\lfloor\frac{D}{J\sqrt2}\right\rfloor\le91 .
\]
For $1\le m\le Y$ set
\[
 \tau_m=\frac1{200}\min\left(210,\max\left(200,
              \left\lfloor\frac{100\sigma(bm)}{bm}\right\rfloor
                      \right)\right).
\]
In a failure $qm$ is practical and $bm\mid qm$, so
$r>2\tau_m qm$. Define
\[
 y_0=\begin{cases}
 \min(2m^2\tau_m/D^2,\ .9999999/J^2)&m\le M,\\
 2m^2\tau_m/D^2&m>M .
 \end{cases}
\]
Write $\tau'_m=y_0 D^2/(2m^2)$ and use $y_q=y_0(q/Q)^2$,
$y_j^-=y_0r_-^{2j}$ and $y^+=\min(1,y_0J^2)$ as before.
We have $r/X_q>y_q$ on failures. All bands are retained
for $m\le M$. For $m>M$ omit the entire term if $y_0\ge1$,
and otherwise keep Section~\ref{sec:17}'s selection of moduli and bands.
For the revised scales we have
$\tau'_m\ge.9999999$ and
$\log(.9999999\cdot 2\cdot235\e^{58.75/2}/241^2)>23$.
Thus the elementary allowance 36 of Section~\ref{sec:20} still applies.
For the individual terms its normalized cost is at most
$36J\sqrt{.00042\cdot212\cdot171/448}/235<.10$.

For $m\le M$ use \eqref{gf} with $w_m$ in the uncut kernel
and the fixed proportions $\pi_{.9}=2/7$, $\pi_1=5/7$ in
the cutoff. The comparison is valid since $29<w_m<35$,
$10/w_m\ge2/7$ and $-\log y_q<11$ on the active range.
In particular, for $0<v\le y_q$ decreasing the coefficient
of $v^{.9}$ from $10/w_m$ to $2/7$ in the cutoff can only
decrease the quantity subtracted, since $v^{.9}\ge v$.
For $m>M$ use Section~\ref{sec:17}'s individual kernel.
For all $m$ the cross term in the integral of $F_r$ gives
an extra saving. Integrating the monomials gives
\[
 \frac{10}I\int_0^1 f(t)(t^{-1/10}-1)H(t)\dd t>.4015,\qquad
 \frac1I\int_0^1 f(t)t^{-.1}\dd t=1+\frac{139}{2261}.
\]
In particular $1.1598+.4015/35>1.171$.
For the grouped cutoff $y^{d+1}\ge y^2$ and the mixture of
the two integrals of $V_{d,10}$ is at least $1.0175I$.
The new principal bounds are therefore
\[
 P_m=\frac1n\sum_{j\in I_m}\nu_m(r_+^{j+1})
 \left[1.000792+\frac{.616}{w_m}-\frac{1.171}{c}-B_{mj}\right],
\]
\[
 B_{mj}=\begin{cases}
 1.0175(1-3.6/a)(y_j^-)^2&m\le M,\\
 (1-b_j/a)(y_j^-)^2\big(1+(1-(y_j^-)^{10})/7\big)&m>M .
 \end{cases}
\]
Here $b_j$ has the definition of Section~\ref{sec:17}. The estimate uses
$1.000792\cdot1390/2261<.616$. In the terms subtracted we
have simply replaced the local upper factor by 1.

\Needspace{4\baselineskip}
\subsection{The uncut zero terms}

The common factorization in Section~\ref{sec:20} still applies to
$F_r(t;w_M,L)$. To use $w_m$ for an individual cofactor,
subtract the correction
\[
 (1/w_M-1/w_m)\,G(t),\qquad
 G(t)=\frac{10}I f(t)(t^{-.1}-1)(1-H(t)/L).
\]
The multiplier lies in $[0,.005]$, as checked at $m=1$.
After extracting $.005$ the remaining nonnegative multipliers
in the $m$-polynomial are at most one. Use its previous norm
and pole bounds for the correction, dropping the prime sum.
In the Mellin transform of $G$ the factor $10$ cancels in
each difference of adjacent fractions with exponents $.9,1$.
This gives an overall factor $1/I$ and a combination of
\[
 \frac1{(s+j+.9)(s+j+1)}
 -\frac1{(s+j+10.9)(s+j+11)},\qquad 0\le j\le20,
\]
with absolute coefficient sum at most $1+3.6/a<1.063$.
At $s=1/2+iv$ the two fractions are majorized by
$P_u(v)/u$ for $u=j+1.4,j+11.4$, respectively.
The additional coefficient of the logarithm for the
correction to $F_r/2$ is thus at most
\[
 C'=\frac{.005\cdot1.063}{4I}(1/1.4+1/11.4)<.00256 .
\]
For $1.4\le u\le31.4$ the additive term inside the Poisson
bound of Section~\ref{sec:20} is at most
$1.66+1.64(\theta_m+\theta_q)$ by separate endpoint bounds.
For $l>2000$ this is below 3. For $M<l\le2000$ the sum of
the pole multipliers is at most $2.81$, and $\log l<7.61$,
so $C'(B_l^++3)$ suffices throughout $l>M$.
For $l\le M$ the extra cost is at most
$C'(4.79+1.66+1.64\cdot2.2)<9\cdot.003$.
The original prime-power saving applies unchanged to the
common kernel.

\Needspace{4\baselineskip}
\subsection{The cutoff zero terms}

The factor $y_q^{d+1/2}$ gives a saving in the norm of
the $q$-polynomial that was dropped in Section~\ref{sec:20}.
Write $E(t)=n^{-1}\sum_{j=0}^{n-1}r_+^{-jt}$ and put
$\kappa=.53$. We check
\[
 E(5.6)<\kappa^2,\qquad
 E(2.8)E(3.8)<\kappa^2 E(1).
\]
Indeed in the cutoff polynomial the $q$-dependent multiplier
is bounded by $(q/(JQ))^{2.8}$. Thus the squared norm bound
is $\kappa^2\mathcal B$ by the exact balance in each band.
In detail, in band $j$ one has
$q/(JQ)\le r_+^{-(n-1-j)}$ and $\sum\xi_q^2Q/q\le n_0/n$.
Cauchy's inequality in each residue class consequently bounds
the squared norm by $n_0D_lE(5.6)$. The pole factors use instead
$\sum\xi_q Q/q=n_0/n$ and the extra factor $q/Q$ in one
of the sums.
The pole product is at most
$n_0^2 J E(2.8)E(3.8)\le\kappa^2\bar r n_0^2$,
so the previous normalized bound on $\theta_q$ is unchanged.

The other polynomial now has frequencies $\log(m\tau'_m)$
in place of $\log m$, with a simultaneous sign reversal
relative to the uncut case. This follows from
$y_q X_q=2\tau'_m qmN/(D^2Q^2)$.
The character is still $\chi(m)$. Orthogonality on the
real axis is unchanged and the Fourier factors remain
nonnegative. Use the sums $A_1,\ldots,A_5$ of Section~\ref{sec:20}
with $x'_m=(y_0J^2)^{1.4}$. For every case we check
\[
 \left(\sum_m x'_m\sqrt{\tau'_m}\right)
 \left(\sum_m\frac{x'_m}{m\sqrt{\tau'_m}}\right)
 \le\min(1.4M A_3,\ 120 A_5),
\]
over the same set as in $A_3$. This bounds the product
at the two poles by dropping the factors $(m/M)^s$.
It gives the former bound $1.54\cdot1.4M/l$ on $\theta_m$
for $l>M$. For $l\le M$ it gives
$1.54\cdot120/(l\lceil120/l\rceil)\le1.54$.
We can therefore multiply the cutoff cost for $l>M$
by $\kappa$, keeping the old cutoff cost for $l\le M$.

In summary use \eqref{twozero} with
\begin{align*}
 C_g&=1.126\sqrt{A_1}+1.172\kappa\sqrt{A_3},\\
 D_g&=(.36-1.121A_2/A_1)\sqrt{A_1}
                     +1.35\kappa\sqrt{A_3}.
\end{align*}
In \eqref{smallzero} and $E_s$ replace $1.122$ by $1.127$.
Use $E_a$ with the new $h_g$. The lower bound 13 in the
logarithmic estimate is permissible since
$2(58.75/4-3)-4\sum_{i=0}^8(2i+1)^{-1}>13$.

\Needspace{4\baselineskip}
\subsection{Sharper shifts for the sieve denominator}

Write $d=16$ for the group and $d=18$ for the individual tail.
Both $K$ and its replacement $K'$ have at most $d$ prime divisors
above 7. Indeed the product of these primes in the group is at most
$\e^{60}$. An extra prime of $b$ above 7 occurs only when $105\mid N$,
and this prime is at most 61. The same saving occurs in the budget
for $K'$. For the tail we may have an additional factor at most 205.
The products of the first 17 and 19 primes above 7 exceed
$\e^{60}$ and $205\e^{60}$ respectively.

Use $C(K)$ with cutoff 300. If $j$ counts the prime factors of
$K$ in $(7,251]$, comparison of Euler factors gives
\[
 \frac{W(K)H_*}{C(K)}\ge R_{d,j}D_K(z),\qquad
 R_{d,j}=\frac{1.00011\prod_{300<p\le10000}(1+1/(p(p-2)))}
                  {(1+1/(307\cdot305))^{d-j}}>1 .
\]
Here $D_K$ has the tapered weight of Section~\ref{sec:15}. The exact ratio
has the product of $1+1/(p(p-2))$ over $p\mid K$, $p>300$ in
the denominator. Each such prime is at least 307.

In $D_K$ omit the prime divisors above 251 by monotonicity.
Repeat the cardinality computation of Section~\ref{sec:19} with at most
18 primes. Separate six possibilities according to the first
of $11,13,17,19,23$ missing from $K$, including the case when
all five divide $K$. Require the earlier primes, skip the first
missing prime and allow both choices for those after it.
For each $j\le d$ let $k$ be the computed lower bound on the
center $B_K$ and $m$ the lower bound on $E_K$ over $[v,13]$.
Thus a lower bound on the shift in \eqref{taperH} is
\[
      2.046+m+(R_{d,j}-1)(v+k+m).
\]
Taking the minimum over cardinalities and the six cases,
\texttt{sharper.py} gives the following lower bounds in units
of $10^{-8}$.
\[
\begin{array}{c|rrr}
 d=16 & v=11&11.25&11.5\\ \hline
 &203954095&204003557&204026415
\end{array}
\]
\[
\begin{array}{c|rrrr}
 d=18 & v=8&9&10&11\\ \hline
 &194649626&199798629&202888613&203872213
\end{array}
\]

\Needspace{4\baselineskip}
\subsection{A shorter sum for the spacing correction}

Only the grouped estimate is changed here. Write $z=z_g$,
$T_l=\eta Q/(bl)$, $\sigma=D_g/C_g$ and
\[
 u_0=\frac{\eta\exp(2h_g)}{kab},\quad
 c_g=c/2-2h_g+\sigma,\quad B=c_g+\log u_0 .
\]
Thus $T_l\le u_0z^2/l$. In the definition of $D_l$ keep the
maximum of $1$, $\rho^2T_l$ and the number of moduli in
the most occupied class. This suffices both for the squared norm bound
and for the pole estimate, and is at most the old $D_l$.
In particular $D_l=1$ when $T_l<1$. For $T_l\ge1$ we have
\[
 \sqrt{D_l}-1\le \rho\sqrt{T_l}\,
 \begin{cases}
 .723& 1\le T_l<4,\\
 .890& 4\le T_l<16,\\
 1&16\le T_l.
 \end{cases}
\]
Indeed $q/b$ is coprime to 105, and $(l,105)=1$. Among the
$1+\lfloor T_l\rfloor$ successive possible positions in the
class, at most the maximum number of units in that many
successive integers modulo 105 can occur. For $1\le i\le15$
these maxima for $i+1$ positions are
$2,2,3,4,4,5,5,6,6,7,7,7,8,8,9$. Use $\rho>.5848$
and check each $i$ at $T_l=i$. The term $\rho^2 T_l$
itself satisfies the required bounds as $\rho<.677$.
The last range follows from Section~\ref{sec:14}.

Put $a_d=\ph(d)\sum_{d\mid j}h_0(j) f_j\ge H_1|\lambda_d|$
where the sum is over the enlarged set of Section~\ref{sec:19},
and set
\[
 V_0=\frac1z\sum_{[d,e]\le u_0 z^2}
                  \frac{a_da_e}{\sqrt{[d,e]}}.
\]
We can replace the expression $W_U-\Delta+\rho W_Vg_m/\sqrt b$
in the grouped estimate by
\[
 W_U+\frac{\rho g_m}{\sqrt b} V_0
    \max\{13+\sigma,\ .723B,\ .890(B-\log4),\ B-\log16\}.
\]
In fact the term 1 of $\sqrt{D_l}$ costs $W_U$. In the
remainder, $T_l\ge j$ implies $\log l+\sigma\le B-\log j$.
Apply the preceding three bounds and use $13+\sigma>0$.
Here $g_m$ has the grouped value $\exp(h_g)\sqrt{\eta/(ka)}$.

To bound $V_0$ take $r=63/64$, and use the largest integer
$k'\le520$ with $r^{k'+1}\ge u_0$. We check $k'\ge290$.
On $93000\le z\le190000$ the program \texttt{spacing.cpp}
uses successive endpoints $z_0,z_1$ starting at 93000 and
taking $z_1=\min(190000,\lceil1.005 z_0\rceil)$.
Use $a_d$ at $z_1$ by monotonicity and divide by $z_0$.
Let $b_d=a_d/\sqrt d$ at that endpoint. A sufficient upper
bound for $z_0V_0$ is
\[
 \sum_{g>1}\sqrt g\left(\sum_{g\mid d} b_d\right)^2
     +\sum_{i+j\ge k'}B_iB_j.
\]
The first sum includes $g=(d,e)$ whenever $d,e$ are not
coprime. In the second sum $B_i$ totals $b_d$ in bin $i$.
Set $H=10^{14}$, $h_0'=H$, $h_{i+1}'=\lceil rh_i'\rceil$.
Use the first $0\le i<520$ for which $d/z_1\ge h_{i+1}'/H$,
putting any remaining $d$ into bin 520.
If $i+j< k'$ then $de/z_1^2\ge r^{i+j+2}\ge u_0$.
The program checks strictness at $k'+1$, so no coprime
pair with $de\le u_0z^2$ is omitted.

All terms $h_0(j)f_j$ are rounded up in units of $10^{-14}$
before forming $a_d$. For $b_d$ divide by $\sqrt d$ rounded
down in units of $10^{-6}$ and round the result up in units of
$10^{-8}$. The multiplier $\sqrt g$ uses the lower rounding
plus one unit. These square root enclosures use exact integer
comparisons. The output is rounded upwards in units of $10^{-5}$.
To check the integer sizes, each $j$ has at most four prime
factors, all above 7, so $h_0(j)<3/j$. Summing over multiples
of $d$ gives $a_d<42$ even after rounding. The stored bound
for $b_d$ is therefore below $43/\sqrt d$ before scaling.
In particular the sum over multiples of $g$ is below
$86\sqrt{190000}/g$. These bounds give less than
$4\cdot 86^2\cdot190000\cdot10^{22}<2^{106}$ in the
scaled quadratic sums, using $\sum g^{-3/2}<3$ and allowing
the square root rounding. The individual scaled linear sums
fit in 64 bits, and the products and quadratic sums use 128 bits.

\Needspace{4\baselineskip}
\subsection{A correction for omitted prime divisors}

For the grouped sum only, when $11.41\le A$ and $c/4-h_g\le12$,
we refine the majorant for $W_U$.  Consider primes $23\le p\le173$
not excluded in the table for the five sums. Define $d_p=c_p/(p-2)$
with $1000c_p$ equal respectively to $58,55,49,44,37$ for $p$ in
$[23,67],(67,83],(83,113],(113,139],(139,173]$.
If $p\mid bN$, then the values $j=pr$ with $r>173$ prime are
available in the table but absent from the true sums. These sets
are pairwise disjoint. As $jh_0(j)\ge p/(p-2)$, each such $p$
reduces the two table bounds $u,u_A$ by at least $d_p,.84d_p$.
Indeed for successive intervals $[v,w]$ starting at $90000$ and
taking $w=v+\lfloor v/200\rfloor+1$ up to at least $170000$, the
program verifies
\[
 \frac{p}{w}\sum_{173<r\le v/p}\left(1-\frac{pr}v\right)
   \begin{cases} 1\\ 1+\log(pr/w)/10\end{cases}
 \ \ge\ \begin{cases} c_p\\ .84c_p\end{cases}
\]
with $r$ prime, using the lower bound on $A(x)$ from Section~\ref{sec:18}.
The two inequalities hold separately.

Let $d$ be the sum of $d_p$ over these primes dividing $bN$ and
$D'$ its bound obtained by including every prime not yet decided
as well as the known divisors omitted in the table. When $D'<u$,
replacing $u,u_A$ by $u-d,u_A-.84d$ reduces $W_U$ by at least
\[
 d\{(c_g-20)(2u-D')+20[u_A+.84(u-D')]\},
 \qquad c_g=2(c/4-h_g)+D_g/C_g.
\]
The separate spacing term stays unchanged. Thus the entire
decrease in this bound for $W_U$ can be used.

\Needspace{4\baselineskip}
\subsection{Combining the estimates and verifying the range}

Use $2.0402$ for the grouped shift, including in $R_0$ and
$d_m$. In the tail use the shifts $1.9464,1.9979,2.0288,2.0387$
starting at $Z_m(a)=8,9,10,11$, respectively. Apart from the
stated changes keep the individual estimates of Section~\ref{sec:20}.
In particular the tail still uses $h=13/4$ and the lower
limit $8.01$ for the logarithm of its sieve level.
For fixed $m$ the altered $\tau'_m$ is independent of $q$,
so Section~\ref{sec:17}'s argument for the frequencies applies.

For clarity, let $C$ be the expression replacing the
parentheses of the grouped $r_g$ in the spacing estimate,
and put
\[
 R_g=\frac{G}{R_0}
       \frac{r_g}{H^--\min(2u,r_g/P_{\min})}.
\]
Compute $r_g$ and $R_g$ before the correction for omitted
primes. Use the Section~\ref{sec:20} dual calculation, including
$R_g$ in $T$. When the bound $D'$ on the omitted-prime
sum is below $u$, put
\[
 \mathcal L=\frac{R_g}{C}
       \big((c_g-20)(2u-D')+20(u_A+.84(u-D'))\big).
\]
For each prime in that correction, subtract $\mathcal L d_p$
from $T$ if the prime is known to divide $bN$ and otherwise
add it to $T_p$ if its status is undecided. We can keep the earlier terms of $T_p$ because
the present loss concerns only $R_g$, while those terms concern
the principal bound or the individual tail. The denominator of $R_g$ is kept fixed,
as allowed by monotonicity of
$r/(H^--\min(2u,r/P_{\min}))$ and of its ratio to $r$.
The tangent parameters remain $iT/100$, $i=88,90,\ldots,100$.
As before $\epsilon,E_s,E_a$ are added outside the dual bound.

The script \texttt{short-range.py} uses the following partition.
The counts refer to the terminal cases in the divisibility
tree. A cell is a closed interval.
\[
\begin{array}{c|rrr}
  L\text{ range}&\text{width}&\text{cells}&\text{terminal cases}\\ \hline
 {[58.75,58.875]}&1/32&4&208\\
 {[58.875,59]}&1/16&2&87\\
 {[59,59.25]}&1/8&2&76\\
 {[59.25,60]}&1/4&3&102
\end{array}
\]
Determine $b$ and split as in Section~\ref{sec:20} with threshold
$.9996$ for further subdivision through 61.
The largest of the 473 terminal bounds occurs on
$[58.75,58.78125]$ with the odd primes through 37 dividing
$N$ and those from 41 to 61 absent. The 100-bit and 160-bit
enclosures give the common upper bound
\[
 \boxed{0.999858102}<1 .
\]
Consequently the candidate weight exceeds the total weight
of failures on every cell. Together with Sections~\ref{sec:1}--\ref{sec:20}
this proves Theorem~\ref{thm:analytic}.\hfill$\square$

\Needspace{9\baselineskip}
\section{The finite computation}\label{sec:22}
This section is unconditional. We first record the elementary
principle behind the computation, due to Pomerance and Weingartner
\cite[Lemma~9]{PW}. Recall that
\[
 M(q)=\max_{\substack{1\le a\le q\\(a,q)=1}}
              \min\{p:\ p\ \text{prime},\ p\equiv a\pmod q\}.
\]

\begin{lemma}\label{lem:power}
Let $q$ be a positive power of two. Every odd integer $N$ with
$M(q)<N\le 2q^2$ is the sum of a prime and a practical number.
\end{lemma}
\begin{proof}
Take the least prime $p\equiv N\pmod q$. Since $N$ is odd,
$p\le M(q)<N$. Thus $a=(N-p)/q$ is a positive integer below
$2q=\sigma(q)+1$. Every prime factor of $a$ can be adjoined to
$q$, giving the practical number $qa=N-p$.
\end{proof}

\Needspace{4\baselineskip}
\subsection{A chain of powers of two}
Pomerance and Weingartner \cite[\S5.1]{PW} reached $2^{71}$
using, in particular, the moduli $2^{23}$ and $2^{35}$.
For a separate verification of the initial range, start with
$3=2+1$ and apply Lemma~\ref{lem:power} successively to the
moduli in the table. Read the left half downwards and then the right.
Each bound on $M(2^a)$ is at most the preceding endpoint.
The row for $a=37$ provides an intermediate check. The row for
$a=42$ can follow $a=27$ directly.
\begin{center}
\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\toprule
$a$ & Upper bound on $M(2^a)$ & Endpoint
 & $a$ & Upper bound on $M(2^a)$ & Endpoint\\
\midrule
$1$ & $3$ & $2^3$ & $9$ & $7\,681$ & $2^{19}$\\
$2$ & $5$ & $2^5$ & $13$ & $321\,647$ & $2^{27}$\\
$3$ & $17$ & $2^7$ & $18$ & $19\,805\,293$ & $2^{37}$\\
$4$ & $41$ & $2^9$ & $27$ & $28\,376\,744\,941$ & $2^{55}$\\
$6$ & $313$ & $2^{13}$ & $37$ & $46\,421\,698\,299\,089$ & $2^{75}$\\
 & & & $42$ & $1\,830\,760\,286\,875\,537$ & $2^{85}$\\
\bottomrule
\end{tabular}
\end{center}
For $a\le27$ we use the \texttt{lower} mode of the program
\texttt{prime-practical-42.cpp}. The largest modulus in this mode has
$2^{26}$ odd classes. For $a\le18$ it searches each progression
directly. At $a=27$ it sieves the first 64 translates and
searches the remaining classes individually. We describe the two larger computations below.

\Needspace{4\baselineskip}
\subsection{The computation modulo \texorpdfstring{$2^{37}$}{2 to the power 37}}
Put $q=2^{37}$. In each odd residue class $a$ we need a
prime of the form $a+kq$. The program \texttt{cover-fast.cpp}
partitions $[0,q)$ into 512 blocks of width $2^{28}$ and uses the
segmented sieve of primesieve 4.2 \cite{Wal} to mark all classes
having a prime with $0\le k<72$. In each period of length 30 the
eight sieve bits stand for the offsets $7,11,13,17,19,23,29,31$.
The program expands four successive bytes into 60 odd positions,
aligns these with the block and takes the union of the bit sets
over the translates. It handles the primes 3 and 5 separately.

For each unmarked class it tests $a+kq$ in increasing order
from $k=72$. Strong probable-prime tests to the first twelve
prime bases suffice below $2^{64}$ by Sorenson and Webster
\cite[Theorem~1.1]{SW}. The program aborts before overflow.
A total of $242\,318\,564$ of the $68\,719\,476\,736$ odd classes
required these individual tests. The result was
\[
 M(2^{37})=46\,421\,698\,299\,089,\qquad
 a=104\,770\,979\,025
\]
for the maximizing class. In particular the overall maximum
exceeds $72q$, so the first stage requires only a bit per
class, with no record of which translate was first.

Trial division independently verified the least prime of the
reported extremal class in each of the 512 blocks. The archive
also gives a factorization of every one of the 337 earlier
members of the class attaining the overall maximum. For
blocks 291 and 390, a second implementation that processes
each prime individually reproduced both the number of
unmarked classes and the maximum. A control calculation gave
$M(2^{23})=997\,427\,777$, as in \cite[\S5.1]{PW}.

An additional computation with \texttt{cover-practical.cpp} gave
$M(2^{36})=20\,523\,017\,077\,561$ at $a=44\,613\,010\,233$.
It used the first seven prime bases below $341\,550\,071\,728\,321$
\cite{Jae}. This computation provides a separate intermediate
check and is unnecessary for the chain in the table.

\Needspace{4\baselineskip}
\subsection{The computation modulo \texorpdfstring{$2^{42}$}{2 to the power 42}}
Set $q=2^{42}$ and $w=2^{29}$. For $0\le i<8192$, block $i$ consists
of the odd integers $a$ in $[iw,(i+1)w)$. Each block therefore
contains $2^{28}$ classes. The aim is to find a prime $a+kq$
below $2^{55}$ in each class. This requires only nonnegative
$k<8192$.

For each block, \texttt{prime-practical-42-fast.cpp} sieves the
translates $0\le k<76$ and records the union of the prime positions
in a bit array indexed by $a$. The segmented sieve uses a modified
version of primesieve 7.5 \cite{Wal}. When the starting integer
exceeds 233, the 48 primes from 7 through 233 are paired.
Each pair $u,v$ uses a mask of period $uv$ bytes, since a byte
represents 30 consecutive integers. The translate starting at 1
uses the ordinary initial sieve so that small primes are retained.
The primes 3 and 5 are handled separately. A separate pass crosses
out multiples of primes between $13\,107$ and $1\,200\,000$,
exclusive of the lower endpoint. The remaining sieve primes are
handled by the other wheel passes. Together these passes cover
all prime divisors up to the square root of the segment endpoint.

For each unmarked $a$, the program tests $a+kq$ in increasing
order from $k=76$ and stops at the first prime. It rejects a block
if the search reaches $2^{55}$ without finding a prime. The strong
tests to the first nine prime bases suffice in this range by Jiang
and Deng \cite[Claim~1 of the preprint]{JD}. In fact the least
composite passing these nine tests is
$3\,825\,123\,056\,546\,413\,051>2^{55}$. This also justifies
the primality tests used in the initial chain.

For comparison with the original implementation, which sieves
90 translates, a block record counts classes whose least prime
exceeds $90q$. It stores the larger of $90q-1$ and the largest
prime found by the individual searches. Whenever the count is
positive this is the exact block maximum, since every class
marked by the sieve has a prime below $76q$.

\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Value\\
\midrule
Completed blocks & $8192$ of $8192$\\
Odd classes & $2\,199\,023\,255\,552$\\
Classes with least prime above $90q$ & $4\,505\,843\,167$\\
Smallest such count in one block & $523\,590$\\
Maximizing block (numbered from zero) & $2184$\\
Maximizing residue $a_*$ & $1\,172\,938\,256\,273$\\
$M(q)=a_*+416q$ & $1\,830\,760\,286\,875\,537$\\
\bottomrule
\end{tabular}
\end{center}

The computation used eight workers on an arm64 Mac. The first
32 blocks were followed by a resumed run of 8160 blocks.
The execution logs agree with all 8192 block records.
Independent trial division verified the prime reported for each
block and the compositeness of every earlier member greater than
one of its class. In total $2\,418\,149$ earlier terms were checked.
For the global maximum, \texttt{factors42.txt} supplies a nontrivial
factor of each of the 416 preceding terms.

The original program reproduced the records for blocks 0--7,
4613 and 8048--8065, and for blocks 2183--2185 surrounding the
maximum. A further run with the 76-translate program on
Linux reproduced blocks 0, 2184 and 8191 without using
saved results. The two programs share sieve code. Checking the extremal
classes verifies the lower bound for $M(q)$. The upper bound relies
on the exhaustive search over all odd classes.

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
The chain through $a=27$ covers all odd integers from $3$ through
$2^{55}$. The computation gives
\[
 M(2^{42})=1\,830\,760\,286\,875\,537
 <36\,028\,797\,018\,963\,968=2^{55}.
\]
Lemma~\ref{lem:power} with $q=2^{42}$ therefore extends the range
through $2q^2=2^{85}$.
\end{proof}

\Needspace{7\baselineskip}
\section*{Computational material}
\phantomsection\addcontentsline{toc}{section}{Computational material}
The accompanying verification files contain the programs, input
tables, checksums and computation logs. The file \texttt{VERIFY.md}
gives the commands for rebuilding the tables and rerunning the
calculations. The six programs for the analytic ranges, in order
of decreasing $L$, are
\texttt{check-averaged.py}, \texttt{check-wide.py},
\texttt{check-refined.py}, \texttt{check-log.py},
\texttt{grouped.py} and \texttt{short-range.py}.
In a subdivision of an interval or a set of prime factors, every
terminal case must pass the strict inequality. The decisions about
where to subdivide affect the cost of the verification.
The supplementary script \texttt{endpoint-checks.py} checks
additional scalar inequalities at 160-bit precision.

The directory \texttt{fast42/completed} contains all records and
logs for the computation at $2^{42}$, together with scripts for
reconciliation and verification of the extremal progression.
The file \texttt{VERIFY.md} distinguishes checks of the recorded
data from a fresh exhaustive run.

The public archive \cite{Data} contains the original block files,
six logs and the two C++ programs for the $2^{42}$ computation.
Its SHA-256 digest, split over two lines, is
\begin{center}\small\ttfamily
95f1636860ac401d16f599da1cfcc008\\
7df53fd9813fe9906c57c047f472bb56
\end{center}
After extraction, \texttt{bash run.sh check 8} checks completeness
and repeats the lower chain. The command \texttt{bash run.sh audit}
checks the extremal classes by trial division. To repeat the
whole sieve, use \texttt{RESULTS=fresh bash run.sh full 8} with a
new output directory. The analytic tables and programs are in
the supplementary files accompanying this paper.

\Needspace{7\baselineskip}
\section*{Use of artificial intelligence}
\phantomsection\addcontentsline{toc}{section}{Use of artificial intelligence}
OpenAI's ChatGPT and Codex were used extensively in developing
the mathematical argument, including the choice of weights,
the derivation of explicit estimates and the search for admissible
parameters. They also generated and ran verification programs,
assisted with literature searches and checks of the argument,
and drafted and revised the manuscript. The exhaustive run modulo
$2^{42}$ was performed by the contributor on a separate machine.

\begingroup
\small
\phantomsection
\endgroup
\end{document}